\documentclass[a4paper]{article}

\usepackage[T1,OT1]{fontenc}
\DeclareFontShape{OT1}{cmr}{m}{scit}{<->ssub*cmr/m/sc}{}
\usepackage{slantsc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage{thmtools,thm-restate}
\usepackage{array,booktabs,enumerate}
\usepackage[dvipsnames]{xcolor}
\usepackage{adjustbox,microtype}
\usepackage{tikz}
\usetikzlibrary{calc,positioning,decorations.pathreplacing}
\usepackage[
  backend=biber,
  bibstyle=numeric,
  citestyle=numeric-comp,
  maxcitenames=3,
  maxbibnames=20,
  sorting=none
]{biblatex}
\usepackage{hyperref}
\usepackage{xurl}
\hypersetup{
  colorlinks,
  allcolors=blue,
  unicode,
  bookmarksopen,
  bookmarksdepth=2,
  pdftitle={Token Sliding on Maximal Outerplanar Graphs},
  pdfauthor={Niranka Banerjee and Duc A. Hoang},
  pdfkeywords={independent set reconfiguration, token sliding, maximal outerplanar graphs, Subway Shuffle, PSPACE-completeness}
}
\usepackage[figure,table]{hypcap}
\usepackage[capitalise,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\crefname{eitem}{}{}
\creflabelformat{eitem}{(#2#1#3)}
\newtheorem{claim}{Claim}
\counterwithin*{claim}{theorem}
\newenvironment{claimproof}[1][\proofname]{\begin{proof}[#1]}{\end{proof}}
\crefname{claim}{Claim}{Claims}
\Crefname{claim}{Claim}{Claims}
\newcommand{\prob}[1]{\textnormal{\textsc{#1}}}
\newcommand{\defprob}[3]{\par\vspace{1mm}\noindent\fbox{\begin{minipage}{\dimexpr\textwidth-2\fboxsep-2\fboxrule\relax}
  #1 \\
  \textbf{Input:} #2 \\
  \textbf{Question:} #3
\end{minipage}}\par\smallskip
}
\tikzset{
  ts site/.style={circle,draw,fill=white,inner sep=0pt,minimum size=3.2mm,line width=.55pt},
  ts spoke/.style={draw=black!65,line width=.45pt},
  ts accent/.style={draw=teal!70!black,line width=1.05pt},
}

\title{\textbf{Token Sliding on Maximal Outerplanar Graphs}}
\author{
  Niranka Banerjee\thanks{
    Graduate School of Engineering, Mie University, Japan.
    Email: \href{mailto:banerjee@eng.mie-u.ac.jp}
    {\texttt{banerjee@eng.mie-u.ac.jp}}.
  }
  \qquad
  Duc A. Hoang\thanks{
    VNU University of Science, Vietnam National University, Hanoi, Vietnam.
    Email: \href{mailto:hoanganhduc@hus.edu.vn}
    {\texttt{hoanganhduc@hus.edu.vn}}.
  }
}
\date{}

\begin{document}
\maketitle

\begin{abstract}
An independent set of a graph $G$ is a set of pairwise nonadjacent vertices of $G$.
Let $I_s$ and $I_t$ be two independent sets of $G$ of the same size, with one token placed on each vertex of $I_s$.
A token-slide moves a token to an unoccupied neighbor of its current vertex, provided that the occupied vertices still form an independent set.
The \textsc{Token Sliding} problem asks whether a sequence of token-slides can transform $I_s$ into $I_t$.
We prove that the problem is $\mathsf{PSPACE}$-complete even for maximal outerplanar graphs.
For the hardness proof, we reduce from \textsc{Subway Shuffle Reconfiguration} as defined by Banerjee and Hoang~[\href{https://arxiv.org/abs/2612.35252v1}{arXiv:2612.35252v1} (2026)].
\end{abstract}

\section{Introduction}\label{sec:introduction}

A \emph{reconfiguration problem} asks whether one feasible solution of a given instance can be transformed into another by a sequence of small changes, each of which preserves feasibility.
For an overview of reconfiguration problems, we refer the reader to the survey of Nishimura~\cite{Nishimura2018}.

An \emph{independent set} of a graph $G$ is a set of pairwise nonadjacent vertices of $G$.
We place one token on each vertex of an independent set.
A \emph{token-slide} moves a token to an unoccupied neighbor of its current vertex, provided that the occupied vertices still form an independent set.
The tokens are indistinguishable, and their number is part of the input.
We study the following problem.
\defprob{\prob{Token Sliding}}
{An undirected graph $G$ and two independent sets $I_s,I_t\subseteq V(G)$ of the same size.}
{Is there a sequence of token-slides from $I_s$ to $I_t$ in $G$?}

On a cycle of length four, two tokens on opposite vertices cannot move, since a slide would leave them adjacent.
Adding a diagonal rules out one of the two independent sets of size two.
More generally, a diagonal can destroy the independence of a set or give a token a new route.
Both effects matter when we try to preserve reachability while triangulating a graph.

Demaine et al.~\cite{Demaine2015} showed that \prob{Token Sliding} can be solved in linear time on trees.
Bartier, Bousquet, and Mouawad~\cite{BartierBousquetMouawad2023} asked whether the problem can be solved in polynomial time on outerplanar graphs.
They asked the same question for triangulated outerplanar graphs.
Banerjee and Hoang~\cite{BanerjeeHoang2026} restated both questions.

For graphs of treewidth exactly two, Banerjee and Hoang~\cite{BanerjeeHoang2026} proved that \prob{Token Sliding} is $\mathsf{PSPACE}$-complete even when a width-two tree decomposition is provided.
As they observed in Remark~8 of that paper, the graphs produced by their reduction are not outerplanar.
Mouawad and Siebertz~\cite{MouawadSiebertz2026} proved that \prob{Token Sliding} is $\mathsf{PSPACE}$-complete on graphs of treewidth at most two.
Their result holds even for outerplanar graphs of pathwidth at most five.
The question for triangulated outerplanar graphs remained open.

We settle the question for triangulated outerplanar graphs.
Our reduction always produces a \emph{triangulated polygon}, that is, a polygon with noncrossing diagonals that divide it into triangles.
Thus, a polynomial-time algorithm for the triangulated case would imply $\mathsf{P}=\mathsf{PSPACE}$.
Since every triangulated polygon is maximal outerplanar (\cref{sec:pre}), the same reduction gives the following theorem.

\begin{restatable}{theorem}{mainthm}\label{thm:main}
\prob{Token Sliding} is $\mathsf{PSPACE}$-complete even for maximal outerplanar graphs.
\end{restatable}

For the hardness part of \cref{thm:main}, we reduce from \prob{Subway Shuffle Reconfiguration}, which is $\mathsf{PSPACE}$-hard by the reduction of Banerjee and Hoang~\cite{BanerjeeHoang2026} (see \cref{lem:source}).
The board consists of a loopless planar graph $D$, possibly with parallel edges, and a map $\chi$ assigning one of two colors to each edge.
A \emph{configuration} orients each edge and places a token of either color at every vertex except one.
A \emph{puzzle move} slides a token along an edge of its color to the vacant vertex, following the direction of the edge, and reverses the edge.
Given two configurations $B_s,B_t$ on the same board, we ask whether puzzle moves can transform $B_s$ into $B_t$.

Given an instance $(D,\chi,B_s,B_t)$, we construct a triangulated polygon $G$ from the board $(D,\chi)$ and assign an independent set $I(B)$ in $G$ to each configuration $B$.
For each puzzle move from $B$ to $B'$, we need a sequence of token-slides from $I(B)$ to $I(B')$.
Conversely, from any sequence of slides from $I(B_s)$ to $I(B_t)$, we must recover a sequence of puzzle moves from $B_s$ to $B_t$.

The \emph{three-vertex example} in \cref{fig:choices} illustrates why both requirements matter.
The board is the path $v_1v_2v_3$, with an orange edge $e_1=v_1v_2$ and a purple edge $e_2=v_2v_3$.
In $B_s$, the edges point from $v_1$ to $v_2$ and from $v_2$ to $v_3$, respectively.
An orange token occupies $v_1$ and a purple token occupies $v_3$.
Moving the orange token from $v_1$ to the vacant vertex $v_2$ reverses $e_1$ and gives $B_t$.
Reversing only $e_1$ in $B_s$ and leaving the tokens in place gives $B_\ast$.
No sequence of puzzle moves from $B_s$ can reach $B_\ast$.
The last move would leave an edge pointing to the vertex just vacated, whereas both edges of $B_\ast$ point away from the vacancy.
Thus, the slides from $I(B_s)$ must allow us to reach $I(B_t)$ but never $I(B_\ast)$.

\begin{figure}[ht]
\centering
\begin{adjustbox}{max width=\textwidth}
\begin{tikzpicture}[font=\small,>=stealth,
    puzzle/.style={circle,draw,inner sep=0pt,minimum size=6.2mm,line width=.6pt},
    orangeToken/.style={fill=orange!35,node contents={$\mathbf O$}},
    purpleToken/.style={fill=violet!65!black,text=white,node contents={$\mathbf P$}},
    vacancy/.style={fill=white,node contents={$\bot$}}]
  \definecolor{orangeEdge}{HTML}{BF4700}
  \foreach \x/\name/\heading/\one/\two/\dir in
    {0/s/Start/orangeToken/vacancy/->,5.25/t/One move/vacancy/orangeToken/<-,10.5/\ast/Reversal alone/orangeToken/vacancy/<-}{
    \begin{scope}[shift={(\x,0)}]
      \node at (1.8,1.43) {$B_{\name}$\quad\heading};
      \node[puzzle] (a) at (0,0) [\one];
      \node[puzzle] (b) at (1.8,0.33) [\two];
      \node[puzzle] (c) at (3.6,0) [purpleToken];
      \draw[draw=orangeEdge,line width=1.35pt,\dir] (a) -- node[above=1pt,text=black] {$e_1\,(\mathrm O)$} (b);
      \draw[draw=violet!90!black,line width=1.35pt,->] (b) -- node[above=1pt,text=black] {$e_2\,(\mathrm P)$} (c);
      \foreach \site/\index in {a/1,b/2,c/3}{
        \node[below=1.5mm,inner sep=2pt] at (\site.south) {$v_{\index}$};
      }
    \end{scope}
  }
\end{tikzpicture}
\end{adjustbox}
\caption{Three configurations on the path $v_1v_2v_3$.
The letters $\mathrm O$ and $\mathrm P$ denote orange and purple, and $\bot$ marks the vacancy.
The two targets have the same edge directions, but only $B_t$ is reachable from $B_s$.}
\label{fig:choices}
\end{figure}

We construct the instance in four steps.
In the first step, we encode the vertex contents and edge directions so that we can recognize the changes allowed by a puzzle move (\cref{sec:choices,sec:checks,sec:score}).
There is one \emph{entry} for the contents of each vertex and one for the direction of each edge.
A move changes two vertex entries and one edge entry.
We record the color at each vertex occupied by a stationary token and the direction of every edge except the one used.
We call the recorded values \emph{marks}.
In the three-vertex example, the marks are the purple token at $v_3$ and the direction of $e_2$.
The entries for $v_1$, $v_2$ and $e_1$ are unmarked in both configurations of the move.
The same marks fit $B_s$, $B_t$ and $B_\ast$.
The unmarked orange token is at the tail of $e_1$ in $B_t$ and at its head in $B_\ast$.

We express the condition on the unmarked token and edge by a sum of weights.
We assign a distinct weight $w(v,c)$ to each pair of a vertex $v$ and a token color $c$.
A vacancy has weight zero.
For a fixed integer $L$, an edge of color $c$ directed out of $v$ receives weight $L-w(v,c)$.
The ranges of the weights ensure that the sum $R$ of the unmarked weights can equal $L$ only with exactly one token and one edge.
Their weights then sum to $L$ precisely when the token has the color of the edge and occupies its tail.
After $e_1$ reverses, for instance, its weight complements that of an orange token at $v_2$, so the sum is $L$ in $B_t$ and differs from $L$ in $B_\ast$.
Now suppose the old entries form a configuration and both the old and the new entries agree with the same marks.
We require the unmarked weights to sum to $L$ both before and after the change.
The marks determine which edge is unmarked and fix the token color at each marked vertex.
If the unmarked edge keeps its direction, the unmarked token stays at its tail and all entries stay fixed.
If the edge reverses, the unmarked token occupies the old tail before the change and the new tail afterwards.
Neither end can therefore be marked.
Since the old tail held the only unmarked token, the new tail must have been vacant.
Thus, the entries either stay fixed or change by one legal move.
Every legal move admits the marks described above.

We need to check the sum twice while keeping the marks fixed.
Following Mouawad and Siebertz~\cite{MouawadSiebertz2026}, we write the entries in an upper row of bits and their marks in a lower row.
We can then change just the upper row between checks and choose new marks in the lower row for the next move.
For each check, we read the bits in a fixed order without changing them.
As we read, we update an integer called the \emph{score}.
In the third step, we will use the space available on paths to test lower bounds on this score.

Initially, each chosen entry contributes its weight and each mark contributes the negative of its weight.
For entries that agree with the marks, these contributions sum to $R$.
We reverse the sign of each contribution when we read its bit.
A choice and its mark may therefore fail to cancel during the reading, but they cancel again once we have read both.
After the last bit, the contributions sum to $-R$.
For a valid encoding, the other terms in the score have fixed values at the two ends.
Lower bounds at these ends can therefore enforce $R\ge L$ and $R\le L$, respectively.
To check that the bits select one value per entry and that the marks agree with these values, we also test the score within each block of bits (\cref{sec:score}).
For instance, we split the choice of one direction between a start bit and a finish bit and allow its mark only between them.

The first step gives us two rows of bits and a sequence of tests.
In the second step, we place the bits in a triangulated polygon $H$ (\cref{sec:rows}).
Since a bit's contribution depends on whether we have read it, $H$ must record both the bit values and our progress along the rows.
The gray vertices in \cref{fig:reading}(a), called \emph{centers}, lie in two rows.
Successive centers in left-to-right order belong to opposite rows and are joined by a thin edge.
At each \emph{turn}, we go from one center to the next in the same row.
The turns alternate between the two rows.
For each bit we put a small graph, called a \emph{switch}, at a turn in its row.
If consecutive bits belong to the same row, we insert an \emph{empty turn} in the other row, with no switch.

The five switches in \cref{fig:reading}(a) form the block for $e_1$ in the three-vertex example.
The first and fifth bits together select $v_1\to v_2$, and the third selects $v_2\to v_1$.
The second and fourth bits record the respective marks.
Thus, the first and fifth bits are one in $B_s$.
Panel (b) enlarges the first switch, the only one whose recording position we show.
The triangle marks $V_1$ before we read this bit and $U_1$ afterwards.
The token placement determines the selected position, which may itself be empty.
For a zero we use $V_0$ and $U_0$.
Each dashed edge joins two positions that record the same bit.
The thin edges from $P$ to $V_0$ and $V_1$ will let us change the bit between readings.
The other two thin edges complete the triangulation by joining the left center to $V_0$ and to the right center.
The thick edges, called \emph{links}, carry the tests on the score.
Panel (c) shows how a path at a vertex $z$ of $H$ can hold tokens in the third step.

\begin{figure}[ht]
\centering
\begin{adjustbox}{max width=\textwidth}
\begin{tikzpicture}[font=\small,>=stealth,
    ts site/.style={circle,draw,fill=white,inner sep=0pt,minimum size=3.55mm,line width=.65pt},
    ts spoke/.style={draw=black!78,line width=.55pt},
    ts accent/.append style={line width=1.6pt},
    match/.style={draw=black,line width=.9pt,dash pattern=on 4pt off 2.4pt}]
  \node[anchor=west,inner sep=0pt] at (0,9.08) {\textbf{(a)}};
  \node[anchor=east] at (2.38,7.19) {Upper row};
  \node[anchor=east] at (2.38,6.17) {Lower row};
  \foreach \k in {0,...,6}{
    \node[ts site,fill=black!18,minimum size=3.96mm,line width=.9pt]
      (t\k) at ({2.86+1.8865*\k},{7.19-1.02*mod(\k,2)}) {};
  }
  \foreach \k/\j in {0/1,1/2,2/3,3/4,4/5,5/6}{
    \draw[ts spoke] (t\k) -- (t\j);
  }
  \foreach \k/\i/\j/\y/\sign/\name in {
      1/0/2/7.19/1/First,2/1/3/6.17/-1/Second,3/2/4/7.19/1/Third,
      4/3/5/6.17/-1/Fourth,5/4/6/7.19/1/Fifth}{
    \draw[ts spoke] (t\i) -- (t\j);
    \begin{scope}[shift={({2.86+1.8865*\k},\y)},x=.49cm,y={\sign*.33cm}]
      \node[ts site,minimum size=3.0mm] (U0) at (-2.04,1.4) {};
      \node[ts site,minimum size=3.0mm] (P) at (-2.92,2.52) {};
      \node[ts site,minimum size=3.0mm] (U1) at (-2.04,3.64) {};
      \node[ts site,minimum size=3.0mm] (V1) at (2.04,3.64) {};
      \node[ts site,minimum size=3.0mm] (V0) at (2.04,1.4) {};
      \draw[ts spoke] (P) -- (V0);
      \draw[ts spoke] (P) -- (V1);
      \draw[ts spoke] (t\i) -- (V0);
      \draw[ts accent] (t\i) -- (U0);
      \draw[ts accent] (U0) -- (P);
      \draw[ts accent] (P) -- (U1);
      \draw[ts accent] (V1) -- (V0);
      \draw[ts accent] (V0) -- (t\j);
      \draw[match] (U1) -- (V1);
      \draw[match] (U0) -- (V0);
      \ifnum\k=1
        \draw[draw=black,fill=orange!80!black,line width=.6pt]
          ([yshift=3pt]V1.north) -- ++(-4pt,7pt) -- ++(8pt,0pt) -- cycle;
      \fi
    \end{scope}
    \ifnum\sign=1
      \node at ({2.86+1.8865*\k},9.08) {\name\ bit};
    \else
      \node at ({2.86+1.8865*\k},4.52) {\name\ bit};
    \fi
  }
  \node at (1.61,8.35) {Five bits for $e_1$};
  \draw[black!45,line width=.45pt] (0,4.10) -- (14.80,4.10);
  \node[anchor=west,inner sep=0pt] at (0,3.68) {\textbf{(b)}};
  \node at (4.12,3.68) {Before reading};
  \node at (11.56,3.68) {After reading};
  \foreach \x/\chosen in {4.12/V1,11.56/U1}{
    \begin{scope}[shift={(\x,0)},x=.72cm,y=.72cm]
      \node[ts site,fill=black!18,minimum size=3.96mm,line width=.9pt] (L) at (-3.85,0) {};
      \node[ts site] (U0) at (-2.04,1.4) {};
      \node[ts site,label={left:$P$}] (P) at (-2.92,2.52) {};
      \node[ts site] (U1) at (-2.04,3.64) {};
      \node[ts site] (V1) at (2.04,3.64) {};
      \node[ts site] (V0) at (2.04,1.4) {};
      \node[ts site,fill=black!18,minimum size=3.96mm,line width=.9pt] (R) at (3.85,0) {};
      \draw[ts spoke] (R) -- (L);
      \draw[ts spoke] (P) -- (V0);
      \draw[ts spoke] (P) -- (V1);
      \draw[ts spoke] (L) -- (V0);
      \draw[ts accent] (L) -- (U0);
      \draw[ts accent] (U0) -- (P);
      \draw[ts accent] (P) -- (U1);
      \draw[ts accent] (V1) -- (V0);
      \draw[ts accent] (V0) -- (R);
      \draw[match] (U1) -- (V1);
      \draw[match] (U0) -- (V0);
      \foreach \i in {0,1}{
        \node[left=3pt] at (U\i.west) {$U_{\i}$};
        \node[right=3pt] at (V\i.east) {$V_{\i}$};
      }
      \draw[draw=black,fill=orange!80!black,line width=.6pt]
        ([yshift=3pt]\chosen.north) -- ++(-4pt,7pt) -- ++(8pt,0pt) -- cycle;
    \end{scope}
  }
  \draw[black!45,line width=.45pt] (0,-.50) -- (14.80,-.50);
  \node[anchor=west,inner sep=0pt] at (0,-.93) {\textbf{(c)}};
  \node at (4.12,-.93) {Room for two more tokens};
  \node at (11.56,-.93) {Room for one more token};
  \foreach \x/\fourth in {4.12/white,11.56/black}{
    \begin{scope}[shift={(\x,-1.59)}]
      \foreach \i/\tone in {0/white,1/white,2/white,3/\fourth,4/white,5/black}{
        \node[ts site,fill=\tone] (p\i) at ({-1.02+.72*\i},0) {};
      }
      \foreach \i/\j in {0/1,1/2,2/3,3/4,4/5}{
        \draw[black,line width=.8pt] (p\i) -- (p\j);
      }
      \node[below=2pt] at (p0.south) {$z$};
      \node[anchor=east,inner sep=0pt] at (-2.04,0) {Entry};
      \draw[->,line width=.7pt] (-1.92,0) -- (-1.31,0);
    \end{scope}
  }
\end{tikzpicture}
\end{adjustbox}
\caption[The two rows of switches and the space on a path]{(a) Five switches for $e_1$ in \cref{fig:choices}.
The triangle singles out the first switch.
(b) The triangle moves from $V_1$ to $U_1$ when we read a one.
The gray vertices are centers.
We use the edges $PV_0$ and $PV_1$ to change the bit.
(c) Each path starts at $z$ and has six vertices.
Black dots mark the tokens.}
\label{fig:reading}
\end{figure}

Reading a bit leaves it unchanged but can change its contribution to the score.
We give $V_0$ and $U_0$ value zero.
For a one, we give $U_1$ the value at $V_1$ plus the required change in score.
The leftmost upper center and the rightmost lower center are the \emph{extreme centers}.
All others are \emph{interior~centers} and have the same positive value.
Adding this value once to the sum over the selected recording positions gives the score.

We next specify which links carry the tests.
In \cref{fig:reading}(b), one path of links runs from the left center through the \emph{$U$ arm} $U_0,P,U_1$ and the other runs from the right center through the \emph{$V$ arm} $V_0,V_1$.
To read a zero, we stop at $U_0$.
To read a one, we continue through $P$ to $U_1$, so we put the test for a one on the link $PU_1$.
An empty turn has a single link joining its two centers.
We use two such turns for the end tests, one in the upper row before the first switch and one in the lower row after the last switch.

While we pass through $P$ to read a one, $V_1$ still records the bit and supplies its contribution to the test.
To change the bit, we keep $P$ chosen while changing the position on the $V$ arm.
We give $P$ a negative value and the extreme centers a larger value than the interior centers.
Each switch contributes the value at a recording position or at $P$.
With one interior center, the sum is negative if at least one switch uses $P$.
With either extreme center, the sum exceeds every bound if at most one switch uses $P$ (\cref{lem:values}).
We must now enforce the bound on each link.

In the third step, we attach a triangulated polygon called an \emph{interlock} to each link and a \emph{private path} to each vertex of $H$ (\cref{sec:lock,sec:graph}).
An interlock has two full placements, one for each end of its link.
In each placement, one end is \emph{clear}, with no occupied neighbor inside the interlock, and the other is \emph{blocked}, with at least two.
The links form disjoint paths called \emph{chains} (\cref{sec:rows}).
Each switch separates two chains in its row, so each row has one more chain than switches.
On each chain, we choose one vertex as its \emph{pivot}.
We put each interlock in the full placement that leaves the end nearer the pivot clear.
The pivot is then clear in every incident interlock, and every other vertex on the chain is blocked by an interlock.
Between successive turns of a reading, one pivot records each bit.
The two remaining pivots are centers, one in each row.

Each vertex of $H$ is a \emph{port} and starts its own private path.
Panels (a) and (b) of \cref{fig:reading} omit the interlocks and private paths.
Each path in (c) has six vertices and holds at most three tokens, so two more can enter through $z$ on the left and one more on the right.

To move a pivot from $x$ to $y$ along a link $xy$, we start with all ports empty and all the spare space on the path at $x$.
If there is enough room, we unload the interlock through $x$ onto its path until we reach the \emph{neutral placement} with both ends clear.
The number of tokens released is the \emph{capacity} at $x$.
Both ends are now clear in every incident interlock and all other ports are empty.
We transfer any remaining space to $y$ by sliding tokens from the path at $y$ across $xy$ until the path at $x$ is full.
We then refill the interlock through $y$ from its path (\cref{lem:local}).
All the spare space is now at the new pivot $y$, but its amount may change if the two capacities differ.

For example, to read the first bit of $e_1$, we move a pivot from the left center through $U_0$ and $P$ to $U_1$, keeping the pivot at $V_1$ fixed (\cref{fig:reading}(b)).
Both $U_1$ and $V_1$ are now pivots.
The private path at $U_1$ has spare space and the one at $V_1$ is full.
All other ports are empty, and neither pivot has an occupied neighbor inside an incident interlock.
We can therefore slide tokens from the path at $V_1$ across the dashed edge to the path at $U_1$.
The spare space thus moves from $U_1$ to $V_1$, and $U_1$ now records the same bit, a one.
We move the pivot from $V_1$ through $V_0$ to the right center.
For the next turn, we transfer the spare space to the lower center adjacent to both upper centers of this switch (\cref{fig:reading}(a) and \cref{sec:realize}).

To reach $U_1$, we had to unload the interlock on $PU_1$ through $P$ onto its private path.
We need the released tokens to fit there precisely when the score just before this bit meets the bound.

Before unloading, each interlock is in its prescribed full placement and every private path except the receiving path is full.
With the total number of tokens fixed, each extra token in the interlocks frees one place on this path.
We choose the capacities accordingly (\cref{sec:lock,sec:graph}).
We add a common shift to the values of the noncenters.
When a pivot moves along $xy$, only the interlock on $xy$ changes its full placement.
We make the change in its token count a fixed positive multiple of the change in the shifted value of the pivot.
Thus, the available space varies with the sum of the shifted pivot values.

The capacity at $x$ uses its shifted value with the same multiplier and a term for the bound on $xy$.
Subtracting the capacity from the available space cancels the contribution of $x$.
At a bit test, the remaining pivots are one interior center and one recording position per switch, so the shifts contribute a fixed amount.
Earlier bits in the scan use their $U$ positions, and the current and later bits use their $V$ positions.
The available space minus the capacity is therefore a positive multiple of the difference between the score and the bound (\cref{eq:space}).
Thus, the tokens fit precisely when the score meets the bound.

In the fourth step, we complete the triangulation and specify the two independent sets (\cref{sec:graph}).
For each private path we add one vertex, called its apex, adjacent to every vertex on that path, including the port, and to one other boundary vertex.
Each path and its apex form a fan of triangles.
Deleting the apices leaves the rows, interlocks and private paths as an induced subgraph.
For $I(B)$ we start at the left end with the bits of $B$ unread and no marks.
These choices fix the full placements of the interlocks, whose token counts may depend on $B$.
For each extra token in the interlocks, we leave one more place free on the path at the leftmost lower center.
The other private paths are full and the apices empty.
The prescribed sets are independent and have the same size (\cref{sec:valid}).
Our output for $(D,\chi,B_s,B_t)$ is $(G,I_s,I_t)$ with $I_s=I(B_s)$ and $I_t=I(B_t)$.

We now explain why this construction preserves reachability.
For the move in \cref{fig:choices}, panel (a) of \cref{fig:trip} shows six independent sets in the simulation.

\begin{figure}[ht]
\centering
\begin{adjustbox}{max width=\textwidth}
\begin{tikzpicture}[font=\small,>=stealth,
    milestone/.style={circle,draw=black,fill=black,text=white,font=\footnotesize\bfseries,
        minimum size=5.75mm,inner sep=0pt,outer sep=.15pt},
    reversal/.style={circle,draw=black,fill=white,line width=.70pt,
        minimum size=2.96mm,inner sep=0pt,outer sep=.15pt},
    check/.style={draw=teal!70!black,line width=1.55pt},
    edit/.style={draw=black!75,line width=.70pt},
    guide/.style={draw=black!48,line width=.5pt,dash pattern=on 3pt off 2pt}]
  \node at (2.31,1.31) {Operation};
  \node at (8.15,1.31) {\textbf{(a)} Direct simulation};
  \node at (12.95,1.31) {\textbf{(b)} With backtracking};
  \draw[black!65,line width=.55pt] (.06,.94) -- (4.56,.94);
  \foreach \x in {6.63,11.43}{
    \draw[black!65,line width=.55pt] (\x-.71,.94) -- (\x+3.75,.94);
    \node at (\x,.58) {Left end};
    \node at (\x+3.04,.58) {Right end};
    \node[anchor=west] at (\x+.38,0) {$I(B_s)$};
    \node[anchor=west] at (\x+.38,-8.96) {$I(B_t)$};
    \foreach \k in {12,26}{
      \draw[guide] ({\x+3.04*\k/38},-1.6) -- ({\x+3.04*\k/38},-8.24);
    }
  }
  \draw[->,line width=.7pt] (15.36,0) -- node[rotate=-90,anchor=north,yshift=-1pt] {Time} (15.36,-8.96);
  \node at (2.31,-.47) {Set marks};
  \node at (2.31,-5.16) {Change the upper row};
  \node at (2.31,-8.49) {Erase marks};
  \draw[decorate,decoration={brace,amplitude=4pt},line width=.65pt]
    (4.83,-.94) -- (4.83,-8.02);
  \node[rotate=-90] at (5.37,-4.48) {Same marks};
  \foreach \t/\state/\first/\second/\arrow in
    {3.08/s/{\mathbf O}/\bot/\rightarrow,7.29/t/\bot/{\mathbf O}/\leftarrow}{
    \node at (2.31,{-\t+1.53}) {Check $B_{\state}$};
    \begin{scope}[shift={(2.96,-\t)},x=.64cm,y=.62cm]
      \foreach \k/\name in {0/v_1,1/v_2,2/v_3,3/e_1,4/e_2}{
        \node at (\k-2,1.52) {$\name$};
      }
      \fill[violet!65!black] (-.5,0) rectangle (.5,1);
      \if s\state
        \fill[orange!35] (-2.5,0) rectangle (-1.5,1);
      \else
        \fill[orange!35] (-1.5,0) rectangle (-.5,1);
      \fi
      \foreach \u in {0,2}{
        \fill[black!14] (\u-.5,-1) rectangle (\u+.5,0);
      }
      \draw[black!65,line width=.48pt] (-2.5,-1) rectangle (2.5,1);
      \draw[black!65,line width=.48pt] (-2.5,0) -- (2.5,0);
      \foreach \u in {-1.5,-.5,.5,1.5}{
        \draw[black!65,line width=.48pt] (\u,-1) -- (\u,1);
      }
      \foreach \u in {0,2}{
        \draw[black,line width=.95pt] (\u-.5,-1) rectangle (\u+.5,0);
      }
      \node[anchor=east] at (-2.6,.5) {$B_{\state}$};
      \node[anchor=east] at (-2.6,-.5) {Marks};
      \node at (-2,.5) {$\first$};
      \node at (-1,.5) {$\second$};
      \node[text=white] at (0,.5) {$\mathbf P$};
      \node at (1,.5) {$\arrow$};
      \node at (2,.5) {$\rightarrow$};
      \foreach \u in {-2,-1,1}{
        \node at (\u,-.5) {\textendash};
      }
      \node at (0,-.5) {$\mathbf P$};
      \node at (2,-.5) {$\rightarrow$};
    \end{scope}
  }
  \foreach \j/\k/\t/\m in {
      0/0/0/1,
      1/0/0.94/2,
      2/6/1.38/0,
      3/0/1.82/2,
      4/30/2.5/0,
      5/18/3.13/0,
      6/38/3.81/3,
      7/32/4.25/0,
      8/38/4.69/3,
      9/38/5.63/4,
      10/8/6.44/0,
      11/20/7.21/0,
      12/0/8.02/5,
      13/0/8.96/6}{
    \ifnum\m=0
      \node[reversal] (b\j) at ({11.43+3.04*\k/38},-\t) {};
    \else
      \node[milestone] (b\j) at ({11.43+3.04*\k/38},-\t) {\m};
    \fi
  }
  \foreach \j/\m in {0/1,1/2,8/3,9/4,12/5,13/6}{
    \node[milestone] (a\m) at ([xshift=-4.80cm]b\j.center) {\m};
  }
  \draw[edit] (a1) -- (a2);
  \draw[check] (a2) -- (a3);
  \draw[edit] (a3) -- (a4);
  \draw[check] (a4) -- (a5);
  \draw[edit] (a5) -- (a6);
  \foreach \p/\q in {0/1,1/2,2/3,6/7,7/8,8/9,12/13}{
    \draw[edit] (b\p) -- (b\q);
  }
  \foreach \p/\q in {3/4,4/5,5/6,9/10,10/11,11/12}{
    \draw[check] (b\p) -- (b\q);
  }
\end{tikzpicture}
\end{adjustbox}
\caption[Two simulations of the same puzzle move]{Two simulations of the move in \cref{fig:choices}.
Time runs downwards.
Each number denotes the same independent set wherever it occurs.
Thin vertical segments show changes at the ends.
The thick lines show the two complete readings with the same marks, framed in the arrays on the left.
A dash denotes an unmarked entry.
In (b), the thin sloping segments follow part of a reading and retrace it.
Open circles mark turns back, and the vertical dashed lines indicate two positions along the rows.}
\label{fig:trip}
\end{figure}

Each column of the arrays on the left summarizes one block of bits.
For $e_1$, the arrow and dash stand for the five bits in \cref{fig:reading}(a).
In \cref{fig:trip}, the horizontal position shows our progress along the rows during a reading.
The thick lines in (a) run from left to right and back.
To change a bit, we visit its switch and return, keeping the pivot at the extreme center of the other row fixed.
We draw these changes vertically, on the left for the marks and on the right for the upper bits.

For example, to change the first bit of $e_1$ from one to zero, we keep the pivot at the rightmost lower center fixed.
Starting at the rightmost upper center, we carry the spare space along the upper row to the switch in \cref{fig:reading}(b).
We cross each intervening switch in this row by reversing the steps for reading its bit.
Successive turns in the same row share a center, so we need no transfer to the lower row.
At the chosen switch, we move the pivot from its right center through $V_0$ to $V_1$.
We transfer the spare space across $V_1U_1$ to $U_1$ and move the pivot at $U_1$ to $P$.
Keeping this pivot at $P$, we transfer the space to $V_1$, move the other pivot to $V_0$ and transfer the space back to $P$.
We then move the pivot at $P$ to $U_0$ and transfer the space across $U_0V_0$ to $V_0$.
We move the pivot at $V_0$ back to the right center, leaving $U_0$ to record the zero.
We retrace our route along the upper row, restoring the intervening switches and returning the spare space to the rightmost upper center.
At each link of this route, we omit the moving pivot from the sum.
The remaining pivots are the fixed lower center and one vertex per switch, with at most one $P$.
Thus, every link test succeeds even if the current bit vector fails the scan.
The proof of \cref{cl:edit}\cref{itm:edit-upper} gives the reverse sequence.
At the left end, the roles of the rows are reversed, so we can set or erase the lower bits there.

From placement~1, which is $I(B_s)$, we set the marks at $v_3$ and $e_2$ to obtain placement~2.
The switches read $B_s$ as we carry the spare space to the right, reaching placement~3.
At the right end, we change the upper bits for $v_1,v_2$ and $e_1$ one at a time.
For $e_1$, we change the first and fifth bits from one to zero and the third from zero to one.
These changes give placement~4, which records $B_t$.
We check the new entries against the same marks on the return to placement~5.
If we wrote $B_\ast$ instead, the orange token would still be at $v_1$ and one of the end tests would fail on the return.
Erasing the marks gives placement~6, exactly $I(B_t)$.
For every legal move from $B$ to $B'$, we can likewise choose common marks and carry out both readings, ending at $I(B')$.
We can thus concatenate the simulations for successive moves (\cref{sec:realize}).

For the converse, suppose we are given any sequence of slides from $I_s$ to $I_t$.
Even in \cref{fig:trip}(b) some slides are undone and repeated.
The outward reading starts at the last occurrence of~2 before the first occurrence of~3.
It crosses the right dashed line three times, and the return reading crosses the left dashed line three times.
For an arbitrary sequence, the numbered intermediate placements may never occur.
The slides may leave space on several paths or use a diagonal inside a switch.
To recover the puzzle moves, we must locate the readings in the sequence itself (\cref{sec:recover}).
First, the slides stay off every apex.
Before a first slide onto an apex, its private path still contains at least three tokens, so at least two would remain adjacent to it (\cref{sec:valid}).
We can therefore follow the interlocks and private paths in the induced subgraph.

To locate the readings, we track the number of tokens inside each interlock relative to its neutral placement.
We call this difference the \emph{load}.
An interlock is \emph{low} if its load is at most two and \emph{high} otherwise.
At high load, every exchange with the interior must use one end, called the \emph{exposed end}.
That end may itself be blocked.
The other end has at least two occupied neighbors inside the interlock and cannot be used even by a slide along an outside edge.
The exposed end stays fixed while the load remains high.

Initially each interlock exposes the end nearer the pivot of its chain.
At most one interlock is low at a time (\cref{sec:valid}).
When an interlock becomes low, its link has the pivot at one end and the other interlocks on that chain already expose their ends nearer this link.
When the load returns to at least three, the newly exposed end becomes the pivot of the chain.
The other chains keep their pivots.

For each maximal interval during which an interlock is low, we record its link and the pivots on the other chains, even if it exposes the same end again afterwards.
The sum of the values of the recorded pivots, with a fixed offset, must meet the bound on the link (\cref{lem:payment}).
Indeed, when the interlock first becomes low, it retains only two more tokens than in its neutral placement.
Each other interlock can hold at most one token above its full count for its exposed end.
Together these allowances save fewer places than we lose if the sum falls even one unit below the bound.
The bound also tells us how many centers a record can retain.
The shift at the noncenters is large enough that retaining a second center in place of a noncenter would put the sum below zero.
Hence a record can retain at most one center.
We must still find which edges occur in the records and when this sum equals the score for reading a bit.

Between consecutive low intervals the pivots are fixed.
In each component of the graph induced by the pivots, we count the places free on their private paths.
For each interlock whose exposed end lies in that component, we add the difference between its full count plus one and its current count.
The extra unit ensures that every term is nonnegative.
A token moving from a private path into an interlock leaves one more place free on the path and decreases the contribution of the interlock by one.
A slide between two ports can use only pivots, since every other port is blocked.
The two pivots are adjacent and hence in the same component, so the changes on their paths cancel as well.
Thus, each slide preserves the count in each component.

Of the fixed pivots between two low intervals, each adjacent record omits just one, the pivot on the chain containing its link.
At $I_s$ and $I_t$ we include records that omit the pivot carrying the spare space.
At a boundary with a low interval, the missing tokens at the affected interlock account for more than half of the total over all components.
They are counted in the component of the omitted pivot.
At a prescribed endpoint, the private path with the spare space plays the same role (\cref{lem:contact}).
Since the counts are conserved, the pivots omitted by consecutive records lie in the same component.

The restriction on the omitted pivots lets us follow progress along the rows.
We show by induction that each record retains one center and one position per switch, as in the initial record, and that the omitted chain lies in the row opposite the retained center (\cref{lem:traces}).
For instance, if the omitted pivot lies inside a switch, the only center among the pivots is in the opposite row, so no diagonal from that switch to a center can take the omitted pivot into another switch.
If the omitted pivot is a center, there are two centers among the fixed pivots, one per row.
The next record must omit one of them, since retaining both would violate the bound.
If the retained center changes, then the two records omit different centers.
These centers must lie in the same component.
Only edges joining consecutive centers in left-to-right order cross between the rows, so the retained center can move by at most one position.
Thus, on any passage from one end to the other, we must visit every intermediate index.

The thin edges at $P$ let us edit a bit while we keep an extreme center fixed.
Retaining $P$ with an interior center would make the sum of the recorded values negative and violate the bound.
The omitted pivot may pass through $P$.
Between consecutive records with interior centers, a change of recording position within a switch can use only a dashed edge and so preserves the bit.
When the center changes, all the switch positions in the record stay fixed.
For a one, the recording position must change from $V_1$ to $U_1$ on a passage to the right.
At such a change, the earlier record retains $V_1$ and omits the pivot at $U_1$.
The only link at $U_1$ is $PU_1$, so its interlock must become low.
In this record, precisely the bits preceding the current bit in the scan use their $U$ positions.
The current bit and all later bits use their $V$ positions, even if the slides have already visited some of these switches and turned back.
The recorded sum therefore gives the score just before this bit and must meet the required bound (\cref{lem:passage}).
The two end links give the initial and final tests, and the initial test implies the bounds for unset bits (\cref{sec:score}).
A return yields the same tests when we read its records in reverse order.

It remains to compare the entries read on successive passages.
A switch can change its chosen position only if it meets the omitted chain, which lies in the row opposite the retained center.
At the right end the retained center is in the lower row, so only upper bits can change.
At the left end only lower bits can change.
If the slides leave an end and return to it without reaching the other end, the interior records preserve the bit values even when the recording positions change.
Thus, an outward passage and the next return check the old and new entries with the same marks.

If there is no passage, the upper bits never change and $B_s=B_t$.
Otherwise, the first outward passage reads $B_s$.
By \cref{lem:common-marks}, if an outward passage reads a configuration, then its return reads the same configuration or the result of one legal move.
The upper bits keep these values until the next outward passage or the prescribed endpoint.
We can therefore apply the same argument to each pair in turn.
At $I_t$ the upper bits record $B_t$, so deleting consecutive repetitions gives a sequence of puzzle moves from $B_s$ to $B_t$.
For $N=|V(D)|+|E(D)|$, the graph has $O(N^5)$ vertices and the construction takes polynomial time (\cref{sec:size}).
Together with the hardness of \prob{Subway Shuffle Reconfiguration} and membership of \prob{Token Sliding} in $\mathsf{PSPACE}$, the reachability equivalence gives \cref{thm:main} (\cref{sec:conclude}).

\section{Preliminaries}\label{sec:pre}

In this section, we describe the operation we use to construct a triangulated polygon and explain why the resulting graph is maximal outerplanar.
We then define \prob{Subway Shuffle Reconfiguration} and state the hardness result from which we start.

All graphs are finite.
Except for the puzzle graph and its orientations, they are simple and undirected.
We use $V(G)$ and $E(G)$ to denote the sets of vertices and edges of a graph $G$, respectively.
For $W\subseteq V(G)$, we denote the subgraph induced by $W$ by $G[W]$.
A graph is \emph{outerplanar} if it admits a plane drawing with every vertex incident with the outer face.
As noted by Six and Tollis~\cite[pp.~26, 31--32]{SixTollis2006}, we can equivalently require a drawing without crossings in which the vertices lie on a circle and the edges are straight segments.
Two chords with distinct endpoints cross precisely when their endpoints alternate around the circle.
Thus, a graph is outerplanar if and only if its vertices admit a cyclic order in which the ends of no two disjoint edges alternate.
An outerplanar graph is \emph{maximal outerplanar} if no edge can be added while preserving outerplanarity.
By Euler's formula, a triangulated polygon on $q$ vertices has $2q-3$ edges.
This number is the maximum for an outerplanar graph on $q\ge3$ vertices, so every triangulated polygon is maximal outerplanar.

We construct the triangulated polygon $G$ of \cref{sec:introduction} by starting with a triangle and repeatedly adding a vertex on a boundary edge.
To \emph{stack} a vertex on a boundary edge $xy$, we join a new vertex $z$ to $x$ and $y$ so that the triangle $xyz$ meets the polygon exactly in the edge $xy$.
The edge $xy$ becomes a diagonal, and $xz$ and $zy$ replace it on the boundary.
Each step gives another triangulated polygon.
Thus, we need only check that each edge used for a stack is still on the boundary when we use it.

We now give the precise definition of the puzzle from \cref{sec:introduction}.
Let $D$ be a loopless planar graph, possibly with parallel edges.
Let $\mathcal C$ be a set of two colors and let $\chi\colon E(D)\to\mathcal C$ assign a color to each edge.
An \emph{assignment} $B=(\vec D,\tau)$ consists of an orientation $\vec D$ of $D$ and a map $\tau\colon V(D)\to\mathcal C\cup\{\bot\}$.
A vertex $v$ with $\tau(v)=\bot$ is vacant.
Each other vertex $v$ holds a token of color $\tau(v)$.
Tokens of the same color are indistinguishable.
The entry at a vertex $v$ is $\tau(v)$, and the entry at an edge is its direction.
Parallel edges retain separate entries even when they have the same color.

A configuration is an assignment with exactly one vacancy.
We need both notions when we recover puzzle moves from token-slides.
We start with a configuration and must prove that the next assignment we read also has exactly one vacancy.

In a configuration $B=(\vec D,\tau)$, a puzzle move along an edge $e$ directed from $u$ to $v$ is possible exactly when $\tau(u)=\chi(e)$ and $\tau(v)=\bot$.
The move slides the token at $u$ to $v$ and reverses $e$.
All other tokens and edge directions stay fixed.
We consider \prob{Subway Shuffle Reconfiguration}, a reconfiguration variant of two-color oriented \prob{Subway Shuffle}~\cite{Brunner2020,Brunner2020b}.
\defprob{\prob{Subway Shuffle Reconfiguration}}
{A tuple $(D,\chi,B_s,B_t)$, where $D$ is a loopless planar graph, possibly with parallel edges, and $\chi\colon E(D)\to\mathcal C$ assigns a color to each edge.
The initial configuration $B_s=(\vec D_s,\tau_s)$ and the target configuration $B_t=(\vec D_t,\tau_t)$ are both defined on $(D,\chi)$.
Each edge keeps its identity and color.
The configurations may differ in edge directions and token placements.
Each placement has exactly one vacancy.}
{Is there a sequence of puzzle moves from $B_s$ to $B_t$?}

The next lemma lets us use two prescribed configurations on the same board as the starting point of our reduction.
It follows from the reduction of Banerjee and Hoang~\cite[Section~3.1, Lemma~4]{BanerjeeHoang2026}.
\begin{lemma}\label{lem:source}
\prob{Subway Shuffle Reconfiguration} is $\mathsf{PSPACE}$-hard.
\end{lemma}

\section{The reduction}\label{sec:construction}

In this section, we construct a \prob{Token Sliding} instance from an instance of \prob{Subway Shuffle Reconfiguration}.
First, we use marks and a sum of weights to describe which entries a puzzle move can change.
We encode the entries and their marks in two rows of bits and express the condition on the sum as lower bounds on a score.
We then build a switch for each bit in its row.
To enforce the bounds, we attach interlocks and private paths to the two rows of switches.
Finally, we complete the triangulation and specify the two independent sets.

We fix an instance $(D,\chi,B_s,B_t)$ of \prob{Subway Shuffle Reconfiguration} throughout \cref{sec:construction,sec:correctness}.
Let $n=|V(D)|$ and $m=|E(D)|$, so that $N=n+m$.
Since each configuration has a vacancy, $n\ge1$.
We construct the same graph $G$ for all pairs of configurations on $(D,\chi)$.
We will specify $I(B)$ for each configuration $B$, so that $I_s=I(B_s)$ and $I_t=I(B_t)$.

\subsection{Recording the entries that stay fixed}\label{sec:choices}

In this subsection, we describe how to record the entries that a puzzle move leaves unchanged.
The two targets in \cref{fig:choices} show why agreement with these marks alone does not certify a legal move.

Let $v_1,\dots,v_n$ and $e_1,\dots,e_m$ be the vertices and edges of $D$ in fixed orders.
We list the $N$ entries of an assignment in vertex order followed by edge order, as in \cref{tab:marks}.
We also fix an order of the two ends of each edge.
In the three-vertex example, we put the end with smaller index first.

We may choose an arbitrary subset of the entries to mark, including the empty set.
A mark at a vertex specifies a token color, and a mark at an edge specifies a direction.
In particular, we cannot mark a vacancy.
Each chosen entry receives exactly one mark.
An assignment \emph{agrees} with the marks if it has the specified value at every marked entry.

For a move along $e$, we mark all tokens except the moving one and all edge directions except that of $e$.
For the move from $B_s$ to $B_t$ in \cref{fig:choices}, this gives the purple token at $v_3$ and the direction $v_2\to v_3$ of $e_2$.
The last row of \cref{tab:marks} shows these marks, with a dash for each unmarked entry as in \cref{fig:trip}.
\begin{table}[ht]
\centering
\begin{tabular}{@{}lccccc@{}}
\toprule
 & $v_1$ & $v_2$ & $v_3$ & $e_1$ & $e_2$\\
\midrule
$B_s$ & $\mathrm O$ & $\bot$ & $\mathrm P$ & $v_1\to v_2$ & $v_2\to v_3$\\
$B_t$ & $\bot$ & $\mathrm O$ & $\mathrm P$ & $v_2\to v_1$ & $v_2\to v_3$\\
$B_\ast$ & $\mathrm O$ & $\bot$ & $\mathrm P$ & $v_2\to v_1$ & $v_2\to v_3$\\
\midrule
Marks & --- & --- & $\mathrm P$ & --- & $v_2\to v_3$\\
\bottomrule
\end{tabular}
\caption{All three configurations in \cref{fig:choices} agree with the marks in the last row.}
\label{tab:marks}
\end{table}

Both $B_t$ and $B_\ast$ agree with the marks in \cref{tab:marks}.
They differ in the location of the orange token.
In $B_s$ and $B_t$, this token occupies the tail of the unmarked edge $e_1$, whereas in $B_\ast$ it occupies the head.

\subsection{Recognizing a puzzle move}\label{sec:checks}

In this subsection, we use a single equality to check that the unmarked token has the color of the unmarked edge and occupies its tail.
We then show why checking this equality with the same marks before and after a reversal forces the head to have been vacant.

To avoid specifying the edge in advance, we assign weights to tokens and edge directions.
We require that the unmarked weights sum to a prescribed integer $L$ only when there is exactly one unmarked token and one unmarked edge.
For these two entries, we want the weights to sum to $L$ precisely when the token has the color of the edge and occupies its tail.
We therefore give distinct weights to the pairs of a vertex and a color.
Each direction receives $L$ minus the weight of the token required at its tail.

We identify orange and purple with $0$ and $1$, respectively.
Let $K=2n+1$ and $L=9K$.
For a token of color $c$ at $v_i$, we set $w(v_i,c)=3K+2(i-1)+1+c$.
A vacancy has weight zero.
For an edge $e$ directed from $u$ to $v$, the weight of this direction is $L-w(u,\chi(e))$.
We say that an assignment is \emph{compatible with the marks} if it agrees with them and
\begin{equation}\label{eq:sum}
 \sum_{\text{unmarked tokens}} w(v_i,c)
 +\sum_{\text{unmarked edges }e=u\to v}\bigl(L-w(u,\chi(e))\bigr)=L.
\end{equation}

In the three-vertex example, $n=3$ gives $K=7$ and $L=63$.
The orange token has weight $22$ at $v_1$ and $24$ at $v_2$.
Thus, $e_1$ has weight $41$ from $v_1$ to $v_2$ and $39$ in the reverse direction.
With the marks in \cref{tab:marks}, the sum is $22+41=63$ in $B_s$ and $24+39=63$ in $B_t$.
In $B_\ast$, it is only $22+39=61$.

The ranges of the weights force the number of unmarked tokens and edges.
Each token weight lies strictly between $3K$ and $4K$, and each direction weight lies strictly between $5K$ and $6K$.
Without a direction weight, two token weights give too little and three already give too much.
Two direction weights alone exceed $9K$.
With one direction weight, we need exactly one token weight.
The weights $w(v_i,c)$ distinguish all pairs of a vertex and a color.
Thus, \cref{eq:sum} holds precisely when there is one unmarked token and one unmarked edge, and the token has the color of the edge and occupies its tail.

Even when \cref{eq:sum} holds, the head of the unmarked edge could hold a marked token while the vacancy lies elsewhere.
The next lemma shows why we check both assignments with the same marks.
If the first assignment is a configuration, then any change that passes both checks is a legal move.
Every legal move also admits such marks.

\begin{lemma}\label{lem:common-marks}
\begin{enumerate}[(a)]
\item\label[eitem]{itm:same} If a configuration $B$ and an assignment $B'$ are compatible with the same marks, then either $B'=B$ or one puzzle move takes $B$ to $B'$.
\item\label[eitem]{itm:move} The two configurations of every puzzle move are compatible with a common set of marks.
\end{enumerate}
\end{lemma}
\begin{proof}
To prove part~\cref{itm:same}, we distinguish whether the unmarked edge keeps its direction or reverses.
For part~\cref{itm:move}, we specify the marks preserved by a puzzle move.
\begin{enumerate}[(a)]
\item In both assignments, the same edge $e$ is unmarked and all other edges have their prescribed directions.
Each assignment contains the marked tokens and exactly one more token, of color $\chi(e)$ at the tail of $e$.
Thus, if $e$ keeps its direction, then the two assignments coincide.

Otherwise, let $u\to v$ be the direction of $e$ in $B$.
Since $D$ has no loops, $u\ne v$.
The unmarked token is at $u$ in $B$ and at $v$ in $B'$, so neither vertex has a mark.
If $v$ held a token in $B$, then it would be a second unmarked token.
Thus, $v$ is vacant in $B$ and, by the same argument, $u$ is vacant in $B'$.
Since $B$ is a configuration, $v$ is its only vacancy.
Moving the token from $u$ to $v$ and reversing $e$ is therefore a legal puzzle move and gives $B'$.
\item For a move along $e$, we mark all other edges and all tokens except the moving one.
In both configurations, the moving token occupies the tail of $e$ and has color $\chi(e)$.
Its weight and the weight of the direction of $e$ therefore sum to $L$.\qedhere
\end{enumerate}
\end{proof}

\subsection{Checking the two rows by lower bounds}\label{sec:score}

In this subsection, we encode the assignments and marks of \cref{lem:common-marks} in two rows of bits.
We describe the bits for each entry and then show how to check both agreement with the marks and \cref{eq:sum} by lower bounds on a score.
We use lower bounds because each test in $G$ will ask whether a path has room for a given number of tokens.

The upper row records the assignment and the lower row records the marks.
To compare two assignments, we read both rows, change only the upper row and read both rows again.
The bits stay fixed during each reading.
For an assignment that agrees with the marks, let $R$ be the sum of the unmarked weights.
The initial score will be a fixed constant plus $R$, and the final score another fixed constant minus $R$.
We achieve this change by giving a marked choice and its mark opposite contributions and reversing the sign of each contribution when we read its bit.
Thus, lower bounds on the initial and final scores can require $R\ge L$ and $R\le L$, respectively.
We must also ensure that the bits specify an assignment and that each mark agrees with its entry.

Each column of the arrays in \cref{fig:trip} stands for a block of bits.
The upper bits specify a choice for the entry and the lower bits specify the mark, if present.
At a vertex, the first and second choices are orange and purple, respectively.
At an edge, they are the direction from the first end to the second and its reverse, using the order fixed in \cref{sec:choices}.
Let $w_1$ and $w_2$ be the weights of these two choices.
A vertex has the additional choice of a vacancy.
To make sure that a mark agrees with its entry, we arrange for the first choice to take two steps and allow its mark only between them.
The order of the steps will distinguish the second choice from a vacancy.

We number the blocks from $0$ to $N-1$.
For block $j$, let $k=2j$.
The block should advance a running integer, called the \emph{rank}, from $k$ to $k+2$.
Each bit has an \emph{event} $a\to b$ with integer starting rank $a$, ending rank $b$ and coefficient $r$.
We read the blocks in order and the bits of each block in the order of \cref{tab:choices}, regardless of their row.
An event is \emph{selected} when its bit is one.
We number the $d=6n+5m$ bits in this order, starting at $1$.
We may set each bit independently.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lclc@{}}
\toprule
Bit & Row & Event & Coefficient\\
\midrule
Start the first choice  & Upper & $k\to k+1$   & $w_1$\\
Mark the first choice   & Lower & $k+1\to k+1$ & $-w_1$\\
Make the second choice  & Upper & $k\to k+2$   & $w_2$\\
Mark the second choice  & Lower & $k+2\to k+2$ & $-w_2$\\
Finish the first choice & Upper & $k+1\to k+2$ & $0$\\
Choose a vacancy        & Upper & $k\to k+2$   & $0$\\
\bottomrule
\end{tabular}
\caption{\centering The bits for one entry in reading order.\linebreak
A vertex uses all six bits and an edge uses only the first five.}
\label{tab:choices}
\end{table}

We start at rank zero and ignore the unset bits.
For a selected event $a\to b$, the current rank must be $a$, and the new rank is $b$.
A selection is \emph{exact} if it meets this requirement at every selected event and ends at rank $T=2N$.

For the three-vertex example, we encode the entries in \cref{tab:marks} using \cref{tab:choices}.
For the unmarked orange token at $v_1$ in $B_s$, we select the first and fifth bits of its block.
They take us from rank $0$ to rank $1$ and then to rank $2$, contributing $22$ in all.
For the vacancy at $v_1$ in $B_t$, we select only the sixth bit of that block, going directly from rank $0$ to rank $2$ with coefficient zero.
At $v_3$, the purple token is marked in all three configurations.
The third and fourth bits of its block are bits $15$ and $16$ of the scan.
Bit $15$ takes us from rank $4$ to rank $6$ with coefficient $27$.
Bit $16$ records the mark, leaves the rank at $6$ and contributes $-27$.

For the unmarked edge $e_1$, the directions $v_1\to v_2$ and $v_2\to v_1$ are the first and second choices, respectively.
In $B_s$, we start and finish the first choice, giving the block $\mathtt{10001}$.
In $B_t$, we make the second choice in one step, giving $\mathtt{00100}$.
The two mark bits, in positions $2$ and $4$ of this block, are bits $20$ and $22$ of the scan.
Both stay zero, so reversing the arrow for $e_1$ in \cref{fig:trip} changes three upper bits.

In general, an exact selection must go from $k$ to $k+2$ within each block.
Earlier blocks end at or before $k$ and later blocks start at or after $k+2$.
We can make the first choice in two steps, the second choice in one step or, at a vertex, choose the vacancy in one step.
The first mark is available only between the two steps of the first choice.
The second mark comes before the finish and the vacancy.
Thus, the only way to be at rank $k+2$ when reading the second mark is to have made the second choice.
This order distinguishes the second choice from the vacancy even though their events have the same endpoints.

Thus, exact selections correspond bijectively to assignments with agreeing marks.
Each marked choice and its mark have opposite coefficients, so their contributions cancel in the initial sum.
In the three-vertex example with the marks in \cref{tab:marks}, bits $15$ and $16$ at $v_3$ contribute $27-27=0$ before we read them.
After we read bit $15$ but before we read bit $16$, their sum is $-27-27=-54$.
Once we have read both, they cancel again.
The initial sum of the selected coefficients is therefore the sum of the unmarked weights.

To enforce exactness, we also keep track of the total selected length.
For $1\le i\le d$, let $a_i\to b_i$ be the event of bit $i$, with length $\ell_i=b_i-a_i$ and coefficient $r_i$.
Let $F$ be the set of selected indices.
For arbitrary bits, we extend the definition of $R$ by setting $R=\sum_{i\in F}r_i$.
Let $\delta=T-\sum_{i\in F}\ell_i$ be the difference between $T$ and this total length.

For a prefix of the bits, let $h$ be the sum of the lengths of its selected events.
We compare the start of the next selected event with $t=\delta+h$.
After we have read all the bits, $h=T-\delta$ and hence $t=T$, even if the selected lengths do not sum to $T$.
We use an initial test, a test at each bit and a final test.
If all preceding tests succeed, then a selected event starting above $t$ must fail its own test.
If the initial test and all bit tests succeed, then a selected event of positive length starting below $t$ forces the final test to fail.

To distinguish the two cases, we use the quadratic \emph{potential} $\Phi(t)=t^2+2\mu t$, where $\mu=L+1+\sum_{i=1}^{d}|r_i|$ includes the absolute coefficients of the unset bits.
For each nonnegative integer $t$, the difference $\Phi(t+1)-\Phi(t)=2t+2\mu+1$ exceeds twice the sum of the absolute coefficients.
Moreover, for a fixed positive length, the increase in potential is strictly larger at a larger starting rank.
For marks, which have length zero, we use their order in \cref{tab:choices}.

A \emph{scan} consists of the following tests.
\begin{enumerate}[(1)]
\item The initial score is $\mu+\mu\delta+R$.
We require it to be at least $\mu+L$.
\item We read the bits in order.
At a selected event, we require a score of at least $\Phi(a_i)$ and then add the \emph{gain} $g_i=\Phi(b_i)-\Phi(a_i)-2r_i$.
At an unset bit, we require a nonnegative score and leave it unchanged.
\item After the last bit, we require a score of at least $\mu+\Phi(T)-L$.
\end{enumerate}
We compute all scores even when a test fails.
The bit vector \emph{passes the scan} if every test succeeds.
For an exact selection, $\delta=0$ and the potential differences telescope.
Thus, the initial and final scores are $\mu+R$ and $\mu+\Phi(T)-R$, respectively, so the two end tests together require $R=L$.
For arbitrary bits, the term $\mu\delta$ in the initial score accounts for the difference in lengths.
The initial test rules out $\delta<0$.
When $\delta>0$, the increase $\mu\delta$ falls short of $\Phi(\delta)$, a difference we use below to rule out a total length smaller than $T$.

The following lemma shows that the tests also force exactness.
Its first part will let us deduce all tests at unset bits from the initial test in \cref{sec:recover}.

\begin{lemma}\label{lem:scan}
For every bit vector, the following hold.
\begin{enumerate}[(a)]
\item\label[eitem]{itm:scana} If the initial test succeeds, then the score is positive after every prefix.
\item\label[eitem]{itm:scanb} The bit vector passes the scan if and only if the selection is exact and $R=L$.
\end{enumerate}
\end{lemma}
\begin{proof}
To prove positivity, we separate the contribution of the ranks from that of the coefficients.
We then show that on a successful scan the difference between $\Phi(t)$ and the contribution of the ranks cannot decrease and must end at zero.
The difference starts nonnegative, so every increase must be zero.
We use this fact to determine the starting ranks of the selected events of positive length.

For a prefix of $j$ bits, let $h$ and $t=\delta+h$ be as above.
Let $\sigma$ be the sum of the selected coefficients still unread minus the sum of those already read.
Reading a selected bit reverses the sign of its coefficient in $\sigma$.
Hence, the score is $\mu+S+\sigma$, where $S=\mu\delta+\sum_{i\in F,\,i\le j}\bigl(\Phi(b_i)-\Phi(a_i)\bigr)$.
By the choice of $\mu$, we have $|\sigma|\le\mu-L-1$.
\begin{enumerate}[(a)]
\item The initial test gives $\mu\delta+R\ge L$.
If $\delta\le-1$, then $\mu\delta+R\le-L-1$.
Hence, $\delta\ge0$.
Every potential difference is nonnegative, so $S\ge0$ and the score is at least $L+1$.

\item We prove the two implications separately.
\begin{itemize}
\item[($\Rightarrow$)]
Suppose that every test succeeds.
As in the proof of part~\cref{itm:scana}, the initial test gives $\delta\ge0$, so $t=\delta+h\ge0$ at every prefix.
At the end, $t=T$ even if the selected lengths do not sum to $T$.
Let $E=\Phi(t)-S$.
Initially, $E=\delta(\delta+\mu)\ge0$.

Suppose that $E\ge0$ just before a selected event $a\to b$ of length $\ell=b-a$.
Its test gives $\Phi(a)\le \mu+S+\sigma\le\Phi(t)+2\mu-1<\Phi(t+1)$.
Since $\Phi$ is increasing on the nonnegative integers, $a\le t$.
The increase in $E$ is therefore $\Phi(t+\ell)-\Phi(t)-\bigl(\Phi(b)-\Phi(a)\bigr)=2\ell(t-a)\ge0$.
An unset bit leaves $E$ unchanged.
Thus, $E$ never decreases along a successful scan.

At the end, $t=T$ and $\sigma=-R$.
The final score is $\mu+\Phi(T)-E-R$.
Using the final test and then the initial test gives $\delta(\delta+\mu)\le E\le L-R\le\mu\delta$.
It follows that $\delta=0$ and $R=L$, and every increase in $E$ is zero.
Every selected event of positive length therefore starts at $t=h$.

For a selected event of length zero, we already know that $a\le t$.
The ending ranks in \cref{tab:choices} are nondecreasing, also across consecutive blocks.
The most recent selected event of positive length, if there was one, ended at $t$.
Otherwise, $t=0$.
In either case, $a=b\ge t$ as well.
Hence, every selected event starts at the required rank and the final rank is $T$.

\item[($\Leftarrow$)]
Suppose that the selection is exact and $R=L$.
The end tests hold with equality.
Before a selected event $a\to b$, the potential differences telescope to $\Phi(a)$, so the score is at least $\Phi(a)+L+1$.
Part~\cref{itm:scana} gives the tests at unset bits.\qedhere
\end{itemize}
\end{enumerate}
\end{proof}

In the three-vertex example, the three vertex blocks use $18$ bits and the two edge blocks use $10$ more.
Thus, the block for $e_1$ occupies bits $19$ through $23$ and the final rank is $T=10$.
In \cref{tab:choices}, each choice weight occurs once with each sign.
The six token weights sum to $22+23+24+25+26+27=147$.
The two directions of $e_2$ have weights $63-25=38$ and $63-27=36$.
Together with the weights of $e_1$, the four direction weights sum to $41+39+38+36=154$.
Thus, the absolute coefficients sum to $2(147+154)=602$ and $\mu=63+1+602=666$.
For $B_s$ with the marks in \cref{tab:marks}, the first three blocks take us to rank $6$.
Their selected coefficients sum to $22$, and the remaining selected coefficients sum to $41$.
Just before bit $19$, the score is therefore $666+\Phi(6)+41-22=8713$, above the threshold $\Phi(6)=8028$.
For $B_\ast$ with the same marks, the selection is exact but fails the initial test, since its initial score is $\mu+61$ instead of the required $\mu+63$.

\subsection{Constructing the two rows}\label{sec:rows}

In this subsection, we construct a triangulated polygon $H$ in which we can express the score of \cref{sec:score} as a sum of values at vertices.
We first describe a switch that records the value of one bit and whether we have read it.
We then arrange the switches in reading order and assign values to their vertices to recover the score after each prefix.

The switch in \cref{fig:bit-turn} is the one enlarged in \cref{fig:reading}(b).
Its five internal vertices are $U_0,P,U_1,V_1$ and $V_0$.
We choose a vertex to record the bit.
The interlocks on the thick edges determine the choice, as we explain in \cref{sec:lock,sec:graph}.
The chosen vertex need not carry a token.

For a bit of value $\beta\in\{0,1\}$, we choose $V_\beta$ before reading it and $U_\beta$ afterwards.
During the transfer we need both vertices.
As we show in \cref{sec:realize}, the two private paths joined by $U_\beta V_\beta$ then have no occupied neighbor outside the joined path.
We can therefore slide tokens across this edge without changing the bit.
To change the bit, we use $P$ at a different stage of the simulation.

We adapt the turns and switches of Mouawad and Siebertz~\cite{MouawadSiebertz2026}.
We first build the two rows of centers, part of which appears in \cref{fig:reading}(a).
Let $\eta$ be the even number of turns specified below.
We start with a triangle on $T_0,T_1,T_2$ and stack $T_i$ on $T_{i-2}T_{i-1}$ for $3\le i\le\eta+1$.
These vertices are the centers.
The even indices give the upper row and the odd indices the lower row, with both rows ordered from left to right.
Thus, two centers in the same row are adjacent precisely when their indices differ by two, and two in different rows are adjacent precisely when their indices differ by one.
The boundary runs along one row and back along the other.
The extreme centers are $T_0$ and $T_{\eta+1}$, and the interior centers are $T_1,\ldots,T_\eta$.

For $1\le j\le\eta$, the turn at index $j$ joins $T_{j-1}$ to $T_{j+1}$ in the same row.
The center $T_j$ lies in the opposite row and is adjacent to both ends of this turn.
We attach an interlock to each link, that is, each thick edge.
An empty turn consists of the single link $T_{j-1}T_{j+1}$.

A turn carrying a bit uses the switch in \cref{fig:bit-turn}, with a separate copy of the five internal vertices for each bit.
The five links form the paths $T_{j-1}U_0PU_1$ and $V_1V_0T_{j+1}$.
The internal vertices $U_0,P,U_1$ form the $U$ arm, and $V_1,V_0$ form the $V$ arm.
The two \emph{matches} are $U_0V_0$ and $U_1V_1$.
The edges $PV_0$ and $PV_1$ let us change the bit.
To triangulate the switch, we keep the base edge $T_{j-1}T_{j+1}$ and add the diagonal $T_{j-1}V_0$ to the original construction.

\begin{figure}[ht]
\centering
\begin{adjustbox}{max width=\textwidth}
\begin{tikzpicture}[font=\small,
    every label/.style={font=\small,inner sep=1pt},
    label distance=4.5pt,
    ts site/.append style={minimum size=3.55mm,line width=.65pt},
    ts spoke/.append style={draw=black!78,line width=.55pt},
    ts accent/.append style={line width=1.6pt},
    match/.style={draw=black,line width=.9pt,dash pattern=on 4pt off 2.4pt}]
  \node[ts site,fill=black!18,minimum size=3.96mm,line width=.9pt,label={below:$T_{j-1}$}] (L) at (-3.85,0) {};
  \node[ts site,label={left:$U_0$}] (U0) at (-2.04,1.4) {};
  \node[ts site,label={left:$P$}] (P) at (-2.92,2.52) {};
  \node[ts site,label={above:$U_1$}] (U1) at (-2.04,3.64) {};
  \node[ts site,label={above:$V_1$}] (V1) at (2.04,3.64) {};
  \node[ts site,label={right:$V_0$}] (V0) at (2.04,1.4) {};
  \node[ts site,fill=black!18,minimum size=3.96mm,line width=.9pt,label={below:$T_{j+1}$}] (R) at (3.85,0) {};
  \draw[ts spoke] (R) -- (L);
  \draw[ts spoke] (P) -- (V0);
  \draw[ts spoke] (P) -- (V1);
  \draw[ts spoke] (L) -- (V0);
  \draw[ts accent] (L) -- (U0);
  \draw[ts accent] (U0) -- (P);
  \draw[ts accent] (P) -- (U1);
  \draw[ts accent] (V1) -- (V0);
  \draw[ts accent] (V0) -- (R);
  \draw[match] (U1) -- (V1);
  \draw[match] (U0) -- (V0);
\end{tikzpicture}
\end{adjustbox}
\caption[A triangulated switch]{The switch in \cref{fig:reading}(b) with its two centers labeled.
The thick edges are links and the dashed edges are matches.
Of the four thin edges, $PV_0$ and $PV_1$ allow a change of bit.
The base $T_{j-1}T_{j+1}$ and the diagonal $T_{j-1}V_0$ complete the triangulation.}
\label{fig:bit-turn}
\end{figure}

To obtain precisely these edges, we stack $V_0$ on $T_{j-1}T_{j+1}$ and $U_0$ on $T_{j-1}V_0$.
Next, we stack $P$ on $U_0V_0$, then $V_1$ on $PV_0$, and finally $U_1$ on $PV_1$.
All five links remain on the boundary.

Odd turns lie in the upper row and even turns in the lower row.
We start with an empty turn and place the switches in the order of the scan.
Before placing each switch, we insert an empty turn if needed to put the bit in the row specified in \cref{tab:choices}.
We finish with one or two empty turns so that $\eta$ is even.
Since an empty turn does not advance the scan, the index $i$ of a bit counts only bits, whereas the index $j$ of its turn also counts the empty turns.

In the three-vertex example, we place the six switches for $v_1$ at turns $3,4,5,6,7,9$.
The next two vertex blocks end at turns $17$ and $25$.
Turn $26$ is empty because bit $19$ belongs to the upper row.
Thus, the five switches for $e_1$ occupy turns $27$ through $31$, alternating between the two rows.
These are the switches in \cref{fig:reading}(a), which shows the centers $T_{26},\ldots,T_{32}$.
The first switch lies on $T_{26}T_{28}$ and the center $T_{27}$ lies in the lower row.

The ports of \cref{sec:introduction} are precisely the vertices of $H$.
The chains formed by the links cover all ports and are pairwise disjoint.
An empty turn continues the same chain.
Each switch ends one chain at $U_1$ and starts the next at $V_1$.
Thus, a row with $d'$ switches has $d'+1$ chains, and $H$ has $d+2$ chains in all.
Within this row, we number the switches from $1$ to $d'$ and the chains from $0$ to $d'$, from left to right.
If a switch is the $k$th in its row, then its $U$ arm lies on chain $k-1$ and its $V$ arm on chain $k$.
Each center lies on the chain whose index is the number of switches to its left in its row.

When we choose one internal vertex per switch on distinct chains in a row, one chain remains free.
The next lemma shows how the free chain determines which switches use their $U$ arms.
After each complete turn of the scan, these are precisely the switches whose bits we have read.

\begin{lemma}\label{lem:chains}
Suppose that we choose one internal vertex in each of the $d'$ switches of a row and that the chosen vertices lie on distinct chains.
For $0\le\nu\le d'$, chain $\nu$ carries none of these vertices if and only if the first $\nu$ switches use their $U$ arms and the remaining switches use their $V$ arms.
\end{lemma}
\begin{proof}
We determine the chosen arms by working from both ends of the row toward the unused chain.\footnote{
The argument adapts the two end patterns of Mouawad and Siebertz~\cite{MouawadSiebertz2026}.}
\begin{itemize}
\item[($\Rightarrow$)]
Only chain $\nu$ is unused.
When $\nu>0$, the vertex on chain $0$ must be on the first $U$ arm.
Continuing to chain $\nu-1$ forces the first $\nu$ choices.
The same reasoning from the right forces the remaining $V$ arms.
\item[($\Leftarrow$)]
The indicated choices occupy chains $0,\dots,\nu-1$ and $\nu+1,\dots,d'$.\qedhere
\end{itemize}
\end{proof}

We now specify where to apply the tests of \cref{sec:score}.
We give each link $f$ a nonnegative threshold $\theta_f$.
The first and last turns are empty, and their links carry the initial and final thresholds, respectively.
If turn $j$ carries bit $i$, then we give its link $PU_1$ threshold $\Phi(a_i)$.
All other thresholds are zero.
The route from $T_{j-1}$ along the $U$ arm reaches $U_0$ before $PU_1$ and $U_1$ after it.
Thus, only a one requires us to meet this threshold in our simulation.
In \cref{sec:recover}, we must also show that a shortcut cannot avoid the test for a one.
Since $T\ge2$ and $\mu>L$, the largest threshold is $\theta_{\max}=\mu+\Phi(T)-L$.

To compare the score with these thresholds, we give each port $z$ an integer value $p(z)$.
For a bit of value $\beta$, we call $V_\beta$ and $U_\beta$ its \emph{$V$ position} and \emph{$U$ position}, respectively.
In the switch for bit $i$, we set $p(V_0)=p(U_0)=0$.
For a one, we set $p(V_1)=-\mu\ell_i+r_i$ and $p(U_1)=\ell_i(a_i+b_i+\mu)-r_i$.
Thus, replacing $V_0$ by $U_0$ leaves the sum unchanged.
For a one, the change is $p(U_1)-p(V_1)=\Phi(b_i)-\Phi(a_i)-2r_i=g_i$.
For instance, bit $19$ of the three-vertex example starts the first choice for $e_1$.
Its event is $6\to7$ and its coefficient is $41$, so $p(V_1)=-625$ and $p(U_1)=638$.
In $B_s$, reading this one adds $1263$ to the score.
In $B_t$, the bit is zero and the score is unchanged.

We must distinguish passing through $P$ from using $P$ to change a bit.
When we read a one, we pass through $P$ on the way to $U_1$ while $V_1$ records the one.
To change a bit, we will keep $P$ chosen on one arm while changing the choice on the other.
We give $P$ a negative value to exclude this second use during a scan.
Let $\Psi$ be the sum of $\max\{|p(U_1)|,|p(V_1)|\}$ over the switches.
When we choose one vertex per switch, the chosen $U$ and $V$ positions together contribute at most $\Psi$ in absolute value.
We give each interior center value $Z=\mu(1+T)$ so that the initial sum equals the initial score.
Let $J=Z+\Psi+\theta_{\max}+1$.
We give $P$ value $-J$ in each switch and both extreme centers value $2J$.

The following lemma relates the sum for one center and one internal vertex per switch to the score.
With an interior center, a nonnegative sum excludes every $P$.
With an extreme center, the sum exceeds every threshold even if we choose one $P$.
We use this bound in \cref{sec:realize} to change a bit.

\begin{lemma}\label{lem:values}
For a set consisting of one center and one internal vertex from each switch, the following hold.
\begin{enumerate}[(a)]
\item\label[eitem]{itm:valuesa} An interior center and at least one $P$ give a negative sum.
\item\label[eitem]{itm:valuesb} An extreme center and at most one $P$ give a sum greater than $\theta_{\max}$.
\item\label[eitem]{itm:valuesc} For a fixed bit vector, the score after each scan prefix equals the sum for an interior center, the $U$ positions of the bits in the prefix and the $V$ positions of the remaining bits.
\end{enumerate}
\end{lemma}
\begin{proof}
To bound the effect of $P$, we compare its value with that of the center and use $\Psi$ for the remaining positions.
We then recover the score by adding the gains of the set bits in order.
\begin{enumerate}[(a)]
\item The sum is at most $Z-J+\Psi=-\theta_{\max}-1$.
\item The sum is at least $2J-J-\Psi=Z+\theta_{\max}+1$.
\item With every bit at its $V$ position, the sum is $Z+\sum_{i\in F}(-\mu\ell_i+r_i)=\mu+\mu\delta+R$.
As we read the bits in order, changing the position of each bit adds its gain when set and zero otherwise.\qedhere
\end{enumerate}
\end{proof}

The restriction to at most one $P$ in \cref{lem:values}\cref{itm:valuesb} applies only to the changes we construct.
At an extreme center, we impose no such restriction on arbitrary sequences of token-slides.

\subsection{Constructing the interlocks}\label{sec:lock}

In this subsection, we attach an interlock to each link of $H$ to enforce the thresholds in \cref{sec:rows}.
We first describe how to block either end of a link by bringing tokens into the interlock.
We then show why changing ends requires moving tokens out of the interlock and choose the capacities according to the threshold.

We adapt the interlock and the placements of Mouawad and Siebertz~\cite{MouawadSiebertz2026}.
Let $x,y$ be the ports at the ends of a link, with capacities $a$ and $b$, respectively, where $a$ and $b$ are integers at least three.
Starting from the neutral placement $I^\circ$ with both ports empty, we will bring in $a$ tokens through $x$ to block $y$, or $b$ tokens through $y$ to block $x$.
In \cref{fig:interlock}, the thin edge $xy$ at the bottom is the link and both capacities are three.
Each vertex of the path $X$ is adjacent to $x$ and each vertex of the path $Y$ is adjacent to $y$.
In $I^\circ$, only the even positions of the \emph{storage path} $\tilde B$ are occupied, giving four tokens in the figure.
Neither port has an occupied neighbor in the interlock.

\begin{figure}[ht]
\centering
\begin{adjustbox}{max width=\textwidth}
\begin{tikzpicture}[font=\small,
    every label/.style={font=\small,inner sep=1pt},
    label distance=4.5pt,
    ts site/.append style={minimum size=3.55mm,line width=.65pt},
    ts spoke/.append style={draw=black!78,line width=.55pt},
    ts accent/.append style={line width=1.6pt}]
  \node[ts site,label={below:$x$}] (x) at (0,0) {};
  \node[ts site,label={below:$y$}] (y) at (8,0) {};
  \node[ts site,label={below right:$X_1$}] (X1) at (0.4,2.72) {};
  \node[ts site,label={above:$X_2$}] (X2) at (-0.53,2.7) {};
  \node[ts site,label={above left:$X_3$}] (X3) at (-1.43,2.35) {};
  \node[ts site,label={above left:$X_4$}] (X4) at (-2.14,1.74) {};
  \node[ts site,label={left:$X_5$}] (X5) at (-2.6,0.91) {};
  \node[ts site,label={below:$X_6$}] (X6) at (-2.75,0) {};
  \node[ts site,label={right:$\tilde B_1$}] (B1) at (5.2,2.72) {};
  \node[ts site,fill=black,label={right:$\tilde B_2$}] (B2) at (5.01,3.54) {};
  \node[ts site,label={above right:$\tilde B_3$}] (B3) at (4.56,4.22) {};
  \node[ts site,fill=black,label={above right:$\tilde B_4$}] (B4) at (3.83,4.65) {};
  \node[ts site,label={above:$\tilde B_5$}] (B5) at (2.98,4.84) {};
  \node[ts site,fill=black,label={above:$\tilde B_6$}] (B6) at (2.1,4.8) {};
  \node[ts site,label={above left:$\tilde B_7$}] (B7) at (1.28,4.63) {};
  \node[ts site,fill=black,label={left:$\tilde B_8$}] (B8) at (0.5,4.18) {};
  \node[ts site,label={below:$Y_1$}] (Y1) at (5.6,1.35) {};
  \node[ts site,label={above:$Y_2$}] (Y2) at (6.6,2.35) {};
  \node[ts site,label={above:$Y_3$}] (Y3) at (7.98,2.75) {};
  \node[ts site,label={above right:$Y_4$}] (Y4) at (9.36,2.39) {};
  \node[ts site,label={right:$Y_5$}] (Y5) at (10.39,1.36) {};
  \node[ts site,label={below:$Y_6$}] (Y6) at (10.75,0) {};
  \draw[ts spoke] (x) -- (X6);
  \draw[ts spoke] (X1) -- (B8);
  \draw[ts spoke] (B1) -- (Y1);
  \draw[ts spoke] (Y6) -- (y);
  \draw[ts spoke] (y) -- (x);
  \draw[ts spoke] (x) -- (X1);
  \draw[ts spoke] (x) -- (X2);
  \draw[ts spoke] (x) -- (X3);
  \draw[ts spoke] (x) -- (X4);
  \draw[ts spoke] (x) -- (X5);
  \draw[ts spoke] (X1) -- (B1);
  \draw[ts spoke] (X1) -- (B2);
  \draw[ts spoke] (X1) -- (B3);
  \draw[ts spoke] (X1) -- (B4);
  \draw[ts spoke] (X1) -- (B5);
  \draw[ts spoke] (X1) -- (B6);
  \draw[ts spoke] (X1) -- (B7);
  \draw[ts spoke] (x) -- (B1);
  \draw[ts spoke] (x) -- (Y1);
  \draw[ts spoke] (y) -- (Y1);
  \draw[ts spoke] (y) -- (Y2);
  \draw[ts spoke] (y) -- (Y3);
  \draw[ts spoke] (y) -- (Y4);
  \draw[ts spoke] (y) -- (Y5);
  \draw[ts accent] (X6) -- (X5);
  \draw[ts accent] (X5) -- (X4);
  \draw[ts accent] (X4) -- (X3);
  \draw[ts accent] (X3) -- (X2);
  \draw[ts accent] (X2) -- (X1);
  \draw[ts accent] (B8) -- (B7);
  \draw[ts accent] (B7) -- (B6);
  \draw[ts accent] (B6) -- (B5);
  \draw[ts accent] (B5) -- (B4);
  \draw[ts accent] (B4) -- (B3);
  \draw[ts accent] (B3) -- (B2);
  \draw[ts accent] (B2) -- (B1);
  \draw[ts accent] (Y1) -- (Y2);
  \draw[ts accent] (Y2) -- (Y3);
  \draw[ts accent] (Y3) -- (Y4);
  \draw[ts accent] (Y4) -- (Y5);
  \draw[ts accent] (Y5) -- (Y6);
\end{tikzpicture}
\end{adjustbox}
\caption[The interlock]{The interlock on the link $xy$ with $a=b=3$ in the neutral placement $I^\circ$.
Here the thick edges show the three paths $X,\tilde B,Y$ inside the interlock.
The black dots mark the four tokens on the even positions of $\tilde B$.}
\label{fig:interlock}
\end{figure}

Suppose that we can supply tokens through either port.
We can bring in three more tokens through $x$.
Each enters at $Y_1$, and we send them in order to $Y_6,Y_4,Y_2$.
All three block $y$, whereas $x$ still has no occupied neighbor in the interior.
Reversing the slides gives the placement in the figure again.
We can also bring in three tokens through $y$ and end with the even positions of $X$ occupied, blocking $x$.
Getting a token into $X$ is harder, since $X_1$ is adjacent to every vertex of the storage path.
We will have to empty that path temporarily.

For general capacities $a,b$, the polygon attached along $xy$ has cyclic order $x,X_{2b},\dots,X_1,\allowbreak\tilde B_{2a+2},\dots,\tilde B_1,\allowbreak Y_1,\dots,Y_{2a},y$.
The three paths $X,\tilde B,Y$ consist of the vertices with the corresponding letters in index order.
We keep all perimeter edges, including $xy$.
We join $x$ to every vertex of $X$ and $y$ to every vertex of $Y$.
The vertex $X_1$ is adjacent to every vertex of $\tilde B$.
Finally, we add $x\tilde B_1$ and $xY_1$.
Besides the triangles in the three fans, the only bounded faces are the triangles $xX_1\tilde B_1,x\tilde B_1Y_1,xY_1y$.
The \emph{interior} of the interlock consists of the $2b+4a+2$ new vertices.

More explicitly, we stack $Y_1$ on $xy$ and then $Y_j$ on $Y_{j-1}y$ for $2\le j\le2a$.
Next, we stack $\tilde B_1$ on $xY_1$ and $X_1$ on $x\tilde B_1$.
We then stack $\tilde B_i$ on $X_1\tilde B_{i-1}$ for $2\le i\le2a+2$, and finally stack $X_j$ on $xX_{j-1}$ for $2\le j\le2b$.

As in \cref{fig:interlock}, the neutral placement $I^\circ$ occupies just the even $\tilde B$ positions.
The \emph{full placements} $F_x$ and $F_y$ add the even $Y$ positions and the even $X$ positions, respectively, to $I^\circ$.
Both ports are empty in all three placements.
Recall that a port is clear if it has no occupied neighbor in the interior, and blocked if it has at least two.
A blocked port can neither hold nor receive a token, even from a blocking neighbor, since another blocker would remain.
We name $F_x$ and $F_y$ after the clear port.
In $F_x$, the $a$ additional tokens on $Y$ block $y$.
In $F_y$, the $b$ additional tokens on $X$ block $x$.
Both ports are clear in $I^\circ$.

For the next two arguments about a single interlock, we assume that it is induced and that only $x$ and $y$ have neighbors outside it.
A \emph{supply} through $z$ slides a token from an outside neighbor onto $z$ and then into the interior.
A \emph{departure} reverses these two slides.
In the schedules below, we keep both ports empty during internal rearrangements and the opposite port empty throughout.
For a supply, all outside neighbors of $z$ except the donor must be empty.
For a departure, all outside neighbors of $z$ must be empty when the token arrives at $z$.
The outside neighbor receiving it must have no other occupied neighbor.

Starting from $I^\circ$, we obtain $F_x$ with $a$ supplies through $x$ and $F_y$ with $b$ supplies through $y$.\footnote{
The two schedules adapt the loading procedure of Mouawad and Siebertz~\cite{MouawadSiebertz2026}.}
\begin{itemize}
\item \textbf{Case 1 (supply through $x$).}
Each of $a$ tokens enters at $Y_1$ and travels to the farthest remaining even $Y$ position.
The destinations are $Y_{2a},Y_{2a-2},\dots,Y_2$ in order.
Earlier tokens are at least two positions beyond the destination, and $\tilde B_1$ stays empty.

\item \textbf{Case 2 (supply through $y$).}
We use $b$ rounds.
After $j$ rounds, the last $j$ even $X$ positions and all even $\tilde B$ positions are occupied, and $Y$ is empty.
For $0\le j<b$, the next round has four parts.
\begin{enumerate}[(1)]
\item\label[eitem]{itm:store-out} For $i$ increasing from $1$ to $a$, we slide the token at $\tilde B_{2i}$ through $\tilde B_1,Y_1$ to $Y_{2a+2-2i}$.
\item\label[eitem]{itm:cross-x} We slide the sole remaining $\tilde B$ token from $\tilde B_{2a+2}$ along $\tilde B$ to $\tilde B_1$, then through $X_1$ to $X_{2b-2j}$.
\item\label[eitem]{itm:store-in} For $i$ increasing from $1$ to $a$, we slide the token at $Y_{2i}$ through $Y_1,\tilde B_1$ to $\tilde B_{2a+4-2i}$.
\item\label[eitem]{itm:resupply} We supply one token through $y,Y_1,\tilde B_1,\tilde B_2$.
\end{enumerate}
In steps~\cref{itm:store-out} and~\cref{itm:store-in}, the nearest token goes to the farthest remaining destination.
On $\tilde B$ and $Y$, every stationary token is at least two positions beyond the route.
Tokens already on $X$ cannot interfere, since $X_1$ is empty and no other vertex of $X$ has a neighbor on $\tilde B$ or $Y$.
In step~\cref{itm:cross-x}, the vertex $Y_1$ is empty and the token entering $X_1$ empties $\tilde B$.
Even in the last round, $X_2$ is empty before the crossing.
The vertex $X_1$ is empty again in step~\cref{itm:store-in}.
In step~\cref{itm:resupply}, the path $Y$ is empty and the nearest storage token is at $\tilde B_4$.
Thus, the round restores $\tilde B$ and fills one new even $X$ position.
\end{itemize}
Before each supply, the supplying port is clear.
The schedules reverse under the departure conditions above and return to $I^\circ$.
In these reverse schedules, each departing token comes from $Y_1$, which is adjacent to both ports.

In the converse direction, we cannot assume that a sequence from $F_x$ to $F_y$ follows either schedule or visits $I^\circ$.
We will show that at some point at most $a+3$ tokens remain in the interior, just two more than in $I^\circ$.

Let $\lambda_X$ count the tokens on $X$ and let $\lambda_Y$ be the number on $\tilde B$ and $Y$ together minus $a+1$.
The load $\lambda=\lambda_X+\lambda_Y$ counts the interior tokens in excess of the $a+1$ tokens of $I^\circ$.
A token on a port does not contribute to the load.
Pairing consecutive vertices gives $\lambda_X\le b$ and $\lambda_Y\le a$.
The loads of $I^\circ,F_x,F_y$ are $0,a,b$, respectively.
We make no assumption that the load stays nonnegative during a sequence of slides.
The interlock is high if $\lambda\ge3$ and low otherwise.
At high load, when exactly one of the two counts is at least two, the exposed end is $x$ if $\lambda_Y\ge2$ and $y$ if $\lambda_X\ge2$.

For sequences starting from either full placement, the following lemma identifies the only end through which tokens can enter or leave the interior at high load.
The exposed end stays fixed while the load remains high, but it may itself have an occupied neighbor in the interior.

\begin{lemma}\label{lem:high}
Suppose that the interlock is induced, only its ports have outside neighbors, and the initial independent set restricts to $F_x$ or $F_y$ on its interior.
Throughout every sequence of token-slides from this set, the following hold.
\begin{enumerate}[(a)]
\item\label[eitem]{itm:counts} At least one of $\lambda_X$ and $\lambda_Y$ is at most one.
\item\label[eitem]{itm:blocked} At high load, exactly one end is exposed.
If it is $x$, then $y$ is blocked and $\lambda\le a+1$.
If it is $y$, then $x$ is blocked and $\lambda\le b+1$.
\item\label[eitem]{itm:stable} A slide with high load before and after it preserves the exposed end.
For a slide between a port and the interior, the port used is the exposed end whenever the load is high immediately before or immediately after the slide.
\end{enumerate}
\end{lemma}
\begin{proof}
To show that the exposed end cannot change at high load, we track $\lambda_X$ and $\lambda_Y$ through each slide.\footnote{
We adapt the load and head of Mouawad and Siebertz~\cite{MouawadSiebertz2026}.
The threshold three accounts for the possible extra token in part~\cref{itm:blocked}.}
At least one count is at most one after every slide.
At high load, the larger count identifies a blocked port.
Changing the exposed end in one slide would require both counts to change.
\begin{enumerate}[(a)]
\item Initially, one count is zero.
In an exchange at $x$, the path $X$ is empty when $x$ is occupied, so $\lambda_X\le1$ on both sides.
In an exchange at $y$, the path $Y$ is empty when $y$ is occupied and $\tilde B$ holds at most $a+1$ tokens, so $\lambda_Y\le1$ on both sides.
Only a slide along $X_1\tilde B_i$ changes both counts.
When $X_1$ is occupied, $\tilde B$ is empty and $\lambda_Y\le-1$, so $\lambda_Y\le0$ on the other side.
Every other slide preserves both counts.
The assertion follows by induction on the number of slides.

\item At load at least three, part~\cref{itm:counts} implies that exactly one count is at least two.
When $\lambda_Y\ge2$, at least two tokens lie on $Y$, since $\tilde B$ holds at most $a+1$ tokens.
They block $y$, and $\lambda_X\le1$ gives $\lambda\le a+1$.
When $\lambda_X\ge2$, the $X$ tokens block $x$ and $\lambda_Y\le1$ gives $\lambda\le b+1$.

\item A change of exposed end in one slide at high load would require both counts to change.
However, $\lambda_Y\le0$ on both sides of a slide along $X_1\tilde B_i$.
The bounds on the counts during exchanges at $x$ and $y$ in part~\cref{itm:counts} give the last assertion.\qedhere
\end{enumerate}
\end{proof}

We now use \cref{lem:high} to choose the capacities of the interlocks attached to $H$.
Let $\mathcal L$ be the set of links, with $m_H=|\mathcal L|$ and $n_H=|V(H)|$.
Unless stated otherwise, sums over $f$ are over the links and sums over $z$ are over the ports.
By part~\cref{itm:blocked} of the lemma, a high interlock can hold at most one token more than the full placement for its exposed end.
Suppose one interlock becomes low while all the others stay high.
At the first low placement, it still holds two tokens more than in its neutral placement.
The other interlocks together hold at most $m_H-1$ tokens above their prescribed full counts.
We therefore multiply thresholds and values by $\alpha=m_H+2$.
As we show in \cref{sec:recover}, missing a threshold by one unit then costs more places than these $m_H+1$ tokens can save.

During a scan, we want to sum the values of one center and one position per switch, as in \cref{lem:values}.
To detect an extra center, we add $R_0=8J$ to the value of every noncenter.
We set $u(z)=p(z)$ for each center and $u(z)=R_0+p(z)$ for each noncenter.
When we later subtract $d$ such shifts, they cancel for the desired set of $d+1$ vertices.
Replacing one noncenter by a second center leaves a shift missing.
In \cref{sec:valid}, we show that this loss of $8J$ makes the sum after subtraction negative.
At a center $z$, we have $1\le p(z)\le 2J$.
At any other port $z$, we have $-J\le p(z)\le J$ and hence $7J\le u(z)\le 9J$.
Thus, $1\le u(z)\le9J$ for every port.

We use the common offset $A=20\alpha J+m_H+3$ to ensure that at most one interlock at a time can be low (\cref{sec:valid}).
To specify which capacity goes at which end, we order the ends $x,y$ of each link $f$ along its chain.
For an empty turn the order is $T_{j-1},T_{j+1}$.
At a switch we follow the paths $T_{j-1}U_0PU_1$ and $V_1V_0T_{j+1}$ in the order written, regardless of how the edges are drawn.
For each $z\in\{x,y\}$, we set $c_f(z)=A+\alpha\bigl(\theta_f+u(z)\bigr)$.
We attach an interlock with capacities $a_f=c_f(x)$ and $b_f=c_f(y)$.
In particular, $A+2\le c_f(z)\le A+10\alpha J$.
The full placement $F_z$ has $c_f(z)$ more interior tokens than $I^\circ$.
For the link $PU_1$ at turn $27$ of the three-vertex example, we have $x=P$ and $y=U_1$.
The threshold is $\Phi(6)=8028$ by \cref{sec:score,sec:rows}.
Reversing the first loading schedule moves $A+\alpha(8028+u(P))$ tokens out through $P$ and takes $F_P$ to $I^\circ$.

The links are distinct boundary edges.
For an empty turn, the edge $T_{j-1}T_{j+1}$ is still on the boundary, since only switches use their base edges for stacking.
Thus, the graph obtained after attaching all interlocks is still a triangulated polygon.

\subsection{Constructing the \prob{Token Sliding} instance}\label{sec:graph}

In this subsection, we provide paths for the tokens that leave the interlocks of \cref{sec:lock}.
We count how many tokens each path can receive and use the capacities of the interlocks to specify the two independent sets.
We then complete the triangulation and show how the space on a path enforces a lower bound on the score.

Following Mouawad and Siebertz~\cite{MouawadSiebertz2026}, we attach a private path of $4A$ vertices to each port $z$, with $z$ as one end.
We call the graph at this stage the \emph{path model}.
We number the positions of the path from $0$ at $z$ to $4A-1$ at the other end.
Only $z$ has neighbors outside the path.
For example, the short paths in \cref{fig:reading}(c) have positions $0$ through $5$.
The left path has a token at position $5$, and the right path has tokens at positions $3$ and $5$.
Each pair of consecutive positions $2j,2j+1$ holds at most one token.
Thus, the path holds at most $2A$ tokens, and we attain this bound by occupying all odd positions.

The \emph{deficit} $t_z$ of the path at $z$ is $2A$ minus its token count.
Thus, $t_z$ measures the room available on the path.
In the \emph{standard placement} of deficit $t$, where $0\le t\le2A$, the occupied positions are exactly $2j+1$ for $t\le j<2A$.
The unoccupied odd positions are those nearest to the port, and the port itself is empty.
We call the path \emph{full} when its deficit is zero.

We now explain how the placements in the interlocks specify the chosen vertices of \cref{sec:rows}.
A \emph{profile} $W$ is a set containing exactly one port of each chain.
We call this port the pivot of that chain.
For a link $f$, let $z_f(W)$ be the end nearer to the pivot of its chain, where distance is measured along the chain.
In the \emph{standard arrangement} of $W$, we put each interlock in the full placement for the end $z_f(W)$ and each private path in its full standard placement.
All ports are empty.
Each pivot is clear in all its incident interlocks.
Each other port is blocked by the next interlock toward the pivot.
In this sense, the pivot plays the role of the dot used by Mouawad and Siebertz~\cite{MouawadSiebertz2026} to orient a weighted path.

To determine how much space to leave on the paths, we first count the tokens in the standard arrangement of $W$.
Let $M(W)$ be this number.
Suppose that we replace a pivot $x$ by its neighbor $y$ on the same chain, obtaining $W'$.
Only the interlock of $f=xy$ changes its full placement.
By the definition of the capacities in \cref{sec:lock}, we have $M(W')-M(W)=c_f(y)-c_f(x)=\alpha\bigl(u(y)-u(x)\bigr)$.
Since token-slides preserve the total number of tokens, an increase of this amount in the interlocks requires the same increase in the total deficit of the private paths.
This comparison does not yet tell us whether slides can make the change.

For a set $Q$ of ports, let $\rho(Q)=\sum_{z\in Q}u(z)-dR_0$, where the last term subtracts the $d$ shifts of \cref{sec:lock}.
We define the \emph{required deficit} of a profile $W$ by $t(W)=A+\alpha\rho(W)$.
Replacing $x$ by $y$ changes $t(W)$ by exactly the difference in the two counts above.
We can obtain every profile from every other profile by such replacements, since the chains are paths.
Thus, $M(W)-t(W)$ has a common value $k_0$ for all profiles.
With $k_0$ tokens and the interlocks in the full placements specified by $W$, the private deficits must sum to $t(W)$.
We will also have to consider placements in which the loads differ from those in the standard arrangement.

The required deficit need not be attainable.
For example, every chain contains a center.
If we choose only centers, then $\rho(W)\le(4-6d)J\le-32J$, since $d\ge6$.
Thus, $t(W)<0$ for this profile.
Whenever we put the entire deficit on one path, we must verify that $0\le t(W)\le2A$.

For each bit vector, the \emph{left profile} has pivots at $T_0,T_1$ and at the $V$ position of each bit.
The \emph{right profile} has pivots at $T_\eta,T_{\eta+1}$ and at the corresponding $U$ positions.
In each row, the $k$th switch uses chain $k$ in the left profile and chain $k-1$ in the right profile.
Thus, the chosen positions occupy distinct chains, leaving the first chain for the leftmost center or the last chain for the rightmost center, respectively.

For a configuration $B$, we take the left profile $W$ for the bits of $B$ with no marks, as in the left pattern of Mouawad and Siebertz~\cite{MouawadSiebertz2026}.
In the standard arrangement of $W$, we replace the full placement of the path at $T_1$ by the standard placement of deficit $t(W)$.
We verify the bounds on this deficit in \cref{sec:valid}.
Both prescribed sets in the three-vertex example use left profiles (see \cref{fig:trip}).
At turn $27$, the pivot for bit $19$ is $V_1$ in placement~$1$ and $V_0$ in placement~$6$.
The same zero is recorded at $U_0$ in placement~$4$ because that placement uses a right profile.
We use the marks at $v_3$ and $e_2$ only during the trip.

To obtain $G$, we return to the triangulated polygon of \cref{sec:lock} and add the private paths by stacking.
Each stack inserts a vertex between two consecutive boundary vertices (\cref{sec:pre}), so every port is still on the boundary.
For each port $z$, let $z^+$ be its clockwise successor there.
This successor may be an interior vertex of an interlock.
The edges $zz^+$ are distinct since the boundary cycle has at least three vertices.
We stack an \emph{apex} $\varphi_z$ on $zz^+$.
Writing $z^{(0)}=z$, we then stack $z^{(i)}$ on $z^{(i-1)}\varphi_z$ for $1\le i<4A$.
Each step creates the edge needed for the next step and leaves the chosen edges of the other ports available.
The vertices $z^{(0)},\ldots,z^{(4A-1)}$ form the private path at $z$.
Deleting all apices leaves exactly the path model as an induced subgraph.
The set $I(B)$ consists of the occupied vertices specified above, with every apex empty.
The output is $(G,I_s,I_t)$, where $I_s=I(B_s)$ and $I_t=I(B_t)$.

We now relate the required deficit to the threshold of a link.
Let $W$ be a profile with pivot $x$ incident with a link $f$ and let $Q=W\setminus\{x\}$.
Substituting the definitions of $t(W)$ and $c_f(x)$ cancels the two terms containing $u(x)$ and gives
\begin{equation}\label{eq:space}
 t(W)-c_f(x)=\alpha\bigl(\rho(Q)-\theta_f\bigr).
\end{equation}
This identity holds for every such profile, whether or not its required deficit is attainable.

To interpret \cref{eq:space} in terms of space, suppose that $0\le t(W)\le2A$.
In the standard arrangement of $W$, we replace only the placement on the path at $x$ by the standard placement of deficit $t(W)$.
All other private paths are full, and the interlocks remain in the full placements specified by $W$.
Unloading the interlock of $f$ from $F_x$ to $I^\circ$ releases $c_f(x)$ tokens.
Thus, the left side of \cref{eq:space} measures the difference between the available space and the space needed.
When $Q$ consists of one interior center, the $U$ positions of the bits in a scan prefix and the $V$ positions of the remaining bits, $\rho(Q)$ is the score after this prefix by \cref{lem:values}\cref{itm:valuesc}.
For these choices, the path has room for all $c_f(x)$ tokens precisely when the score meets the threshold of $f$.
In \cref{sec:realize}, we show how to bring the entire deficit to the required path.
In \cref{sec:recover}, we must also deal with sequences that distribute the deficit among several paths.

\section{Correctness and running time of the reduction}\label{sec:correctness}

In this section, we prove that the reduction in \cref{sec:construction} preserves reachability.
We first verify that the two prescribed sets are independent and have the same size, and that every sequence of slides from $I_s$ stays in the path model.
We then use this model to simulate each puzzle move.
For the converse, we recover a sequence of puzzle moves from $B_s$ to $B_t$ given any sequence of slides from $I_s$ to $I_t$.
Finally, we bound the size and running time of the reduction and prove \cref{thm:main}.

\subsection{Properties of the constructed instance}\label{sec:valid}

In this subsection, we use the required deficit of \cref{sec:graph} to verify that the prescribed placements are independent sets of size $k_0$.
We then show that no sequence of slides from $I_s$ can put a token on an apex.
Before the first such slide, all slides would lie in the path model.
It therefore suffices to show that each private path retains enough tokens during every such sequence to prevent the proposed slide.

To bound the deficit, we estimate $\rho(Q)$ for a profile $W$ of size $d+2$ and for the set of size $d+1$ obtained by omitting one pivot as in \cref{eq:space}.
Suppose that $Q$ consists of $d+b$ ports, where $b$ is one or two, and that $j$ of them are centers.
The noncenters contribute $d+b-j$ shifts of $R_0=8J$.
Each center has value at most $2J$.
In each switch, $U_0$ and $V_0$ have value zero and $P$ has negative value before the shift.
It therefore suffices to bound the unshifted contribution of $U_1$ and $V_1$ from above.
Both may belong to $Q$, so we use twice the larger of their absolute values.
Thus, $\rho(Q)\le(b-j)8J+2jJ+2\Psi$.

For $b=1$ and $j\ge2$, the right side is negative, since $\Psi<J$.
Consequently, a set of $d+1$ ports with nonnegative $\rho(Q)$ can contain at most one center.
For $b=2$, the same estimate gives $\rho(Q)\le18J$.
Applying this bound to a profile $W$ and using $A=20\alpha J+m_H+3$ gives $t(W)+m_H=A+\alpha\rho(W)+m_H\le2A-3$.

In the left and right profiles of a bit vector, the $d$ shifts cancel in $\rho(W)$.
The two centers contribute $2J+Z$ and the remaining unshifted sum is at least $-\Psi$.
Hence, $t(W)\ge A$ at both ends.
Together with $t(W)+m_H\le2A-3$, this bound shows that the path at $T_1$ can accommodate the prescribed deficit of each left profile.
All ports are empty, each interlock is full and the private paths are in standard placement.
Thus, $I_s$ and $I_t$ are independent sets, each of size $M(W)-t(W)=k_0$ for its respective profile.

We now follow a sequence of token-slides in the path model starting at $I_s$.
Each interlock is induced and only its ports have outside neighbors, so \cref{lem:high} applies.
An independent set is \emph{all-high} if every interlock is high.
A \emph{high interval} is a maximal run of all-high independent sets.
A \emph{low interval} is a maximal run of independent sets, each of which has at least one low interlock.
The sequence may end during a low interval.
For each link $f$, let $\lambda_f$ denote the current load of its interlock.

The next lemma justifies working in the path model throughout a sequence from $I_s$.
The exposed ends determine a fixed profile during each high interval.
Even when an interlock becomes low, each private path retains enough tokens to prevent a slide onto its apex.

\begin{lemma}\label{lem:profile}
The prescribed independent sets and the graph $G$ have the following properties.
\begin{enumerate}[(a)]
\item\label[eitem]{itm:profile} In every sequence of token-slides from $I_s$ in the path model, each high interval has a fixed profile $W$ such that every link $f$ exposes $z_f(W)$.
Throughout each low interval, exactly one interlock is low, say that of $f=xy$.
The pivot of its chain immediately before this interval belongs to $\{x,y\}$.
If an all-high set immediately follows the interval, then only this pivot can change, and it again belongs to $\{x,y\}$.
Every private path holds at least three tokens throughout the sequence.
\item\label[eitem]{itm:apices} The graph $G$ is maximal outerplanar and $I_s$ and $I_t$ are independent sets of size $k_0$.
Every sequence of token-slides in $G$ from $I_s$ stays in the path model.
Conversely, every sequence in the path model is a sequence in $G$ with all apices empty.
\end{enumerate}
\end{lemma}
\begin{proof}
To rule out a first slide onto an apex, we assign profiles inductively and count the tokens missing from the corresponding standard arrangements.
The same count rules out two interlocks of load at most three at the same time and leaves at least three tokens on each private path.

\begin{enumerate}[(a)]
\item We start with the prescribed left profile.
For each high link $f$, we require $z_f(W)$ to be its exposed end.
While a link is low, we retain its previous choice of end.
At an all-high set, these requirements determine the profile uniquely, since a link separating two possible pivots would have to expose both ends.
Every nonpivot is then blocked by the next link toward the pivot of its chain.

Suppose that we have assigned $W$ at the current set.
Compared with the standard arrangement, the private path at $z$ is missing $t_z$ tokens.
The interior at $f$ is missing $c_f(z_f(W))-\lambda_f$ tokens.
The latter number can be $-1$, so we add one for each link.
Since the actual number of tokens is $k_0$, we have
\begin{equation}\label{eq:missing}
 \sum_z t_z+\sum_f\bigl(c_f(z_f(W))+1-\lambda_f\bigr)
   =M(W)-k_0+m_H=t(W)+m_H\le2A-3 .
\end{equation}
Each private deficit is nonnegative.
For a high link, the corresponding term is nonnegative by \cref{lem:high}\cref{itm:blocked}.
For a low link, the same follows from $\lambda_f\le2$.
Each load of at most three contributes at least $A$, since $c_f(z_f(W))\ge A+2$.
Hence, at most one load is at most three.
Also, $t_z\le2A-3$ for every $z$, so each private path holds at least three tokens.

No edge joins two interlock interiors.
Thus, a slide changes at most one load, and by at most one.
Each link that stays high retains its exposed end by \cref{lem:high}\cref{itm:stable}.
We distinguish four cases for the next slide.
\begin{itemize}
\item \textbf{Case 1 (all links stay high).}
We keep $W$.
\item \textbf{Case 2 (a link $f$ becomes low).}
The load of $f$ falls from three to two.
By the bound before the slide, every other load was at least four.
By \cref{lem:high}\cref{itm:stable}, the slide goes from the interior of $f$ to the end exposed before the slide, say $x$.
If $x$ were not the pivot, then the next link toward the pivot would block $x$.
That link is different from $f$, which exposes $x$.
Hence, $x$ is the pivot, and we retain $W$.
\item \textbf{Case 3 (a low link $f$ stays low).}
All other loads were at least four before the slide and remain at least three afterwards.
These links stay high and keep their exposed ends, so we retain $W$.
\item \textbf{Case 4 (a low link $f$ becomes high).}
Only the load of $f$ changes, so all other links stay high and keep their exposed ends.
On the chain of $f$, these ends point toward $f$.
The newly exposed end of $f$ becomes the pivot, even if it is the old pivot.
The resulting profile has the required exposed ends.
\end{itemize}
In each case, \cref{eq:missing} applies at the new set with the assigned profile.
In Case~3, $f$ still has load at most two, so every other load is again at least four.
The induction proves part~\cref{itm:profile}.

\item The stacking construction gives maximal outerplanarity by \cref{sec:pre}.
We have verified the sizes and independence above.
Suppose that there is a first slide onto an apex $\varphi_z$.
The preceding sequence lies in the induced path model.
By part~\cref{itm:profile}, the private path at $z$ has at least three tokens immediately before the slide.
Even if one of them moves, at least two remain adjacent to $\varphi_z$.
A slide from the extra neighbor $z^+$ would leave every one of them in place.
Conversely, leaving the apices empty preserves every slide in the induced path model.\qedhere
\end{enumerate}
\end{proof}

\subsection{Simulating puzzle moves by token-slides}\label{sec:realize}

In this subsection, we use the path model of \cref{lem:profile}\cref{itm:apices} to simulate one puzzle move.
As in \cref{fig:trip}(a), we check the old configuration on the way across the rows and the new one on the way back, using the same marks.
We first describe two operations on the pivots.
We then use them to cross the rows and to change bits at the two ends of the trip.

We can transfer the deficit between pivots without changing the profile, or we can move a pivot along its chain and possibly change the required deficit.
Moving a pivot from $x$ to $y$ does not mean sliding a token from $x$ to $y$.
For a profile $W$ with $0\le t(W)\le2A$ and a pivot $z\in W$, let $S(W,z)$ denote the placement described just after \cref{eq:space}, with the entire deficit at $z$.
Each interlock is in the full placement specified by $W$, the path at $z$ is in standard placement of deficit $t(W)$ and every other private path is full.
All ports are empty, and each interlock incident with a pivot leaves that pivot clear.

We first keep $W$ fixed.
The private paths at two adjacent ports $x,y$ together with $xy$ form an induced path.
By the path rearrangement lemma of Mouawad and Siebertz~\cite[Lemma~11]{MouawadSiebertz2026}, two independent sets of the same size on an induced path can be transformed into each other by slides along the path, provided that no outside neighbor of the path is occupied.
When $x$ and $y$ are pivots of $W$, this condition holds in $S(W,x)$ and $S(W,y)$, since all other ports are empty and both pivots are clear in their incident interlocks.
The joined path holds $4A-t(W)$ tokens in either placement.
Thus, we can transfer the entire deficit from $x$ to $y$ while keeping all tokens outside the path fixed.
Repeating this operation lets us transfer the deficit between two pivots in the same component of $H[W]$.

To change the profile, we move a pivot across a link $f$ with ends $x,y$ in the chain order of \cref{sec:lock}.
Let $Q$ consist of one pivot of each chain other than that of $f$, and let $W_x=Q\cup\{x\}$ and $W_y=Q\cup\{y\}$.
By \cref{eq:space}, the required deficit at either end is at least the number of tokens to be released there if $\rho(Q)\ge\theta_f$.
The next lemma shows that this inequality suffices to realize both placements and move the pivot from $x$ to $y$.
In \cref{sec:recover}, we will show that the same inequality is necessary even to make the interlock low.

\begin{lemma}\label{lem:local}
If the pivots $Q$ outside the chain of $f=xy$ satisfy $\rho(Q)\ge\theta_f$, then $S(W_x,x)$ and $S(W_y,y)$ are well defined and reachable from each other by token-slides.
\end{lemma}
\begin{proof}
To move the pivot from $x$ to $y$, we unload through $x$, transfer the remaining deficit across $xy$ and load through $y$.\footnote{
The cancellation of the port value and the three steps of the simulation adapt the payment test and the simulation of Mouawad and Siebertz~\cite{MouawadSiebertz2026}.}
By \cref{eq:space}, the remaining deficit is the same at either end, since $t(W_x)-c_f(x)=t(W_y)-c_f(y)=\alpha\bigl(\rho(Q)-\theta_f\bigr)\ge0$.
Thus, $t(W_x)\ge c_f(x)$ and $t(W_y)\ge c_f(y)$.
The bound $t(W)+m_H\le2A-3$ in \cref{sec:valid} puts both deficits below $2A$, so both placements exist.
Let $r$ be the common nonnegative difference.

The interlock of $f$ is induced in the path model and only its ports have outside neighbors.
Since $x$ and $y$ are consecutive on their chain, only $f$ changes its exposed end.
All other interlocks incident with either port leave that port clear.
We reverse the loading schedule for $F_x$ in \cref{sec:lock}.
Before each of the $a_f$ departures, the current deficit $t$ at $x$ exceeds $r$.
Hence, position $1$ is empty, as are all other outside neighbors of $x$.
The departing token travels through $x$ to position $2t-1$.
The nearest stationary token, if present, is at $2t+1$.
The path is therefore in standard placement again, with deficit $t-1$.

After the last departure, the interlock is in the neutral placement $I^\circ$ and the deficit at $x$ is $r$.
Both ports are clear and the joined path has no occupied neighbor outside it.
The path rearrangement lemma transfers the remaining deficit to $y$.

Finally, we load through $y$ with $b_f$ supplies.
Before each supply, the current deficit $t$ there is less than $t(W_y)$, which is less than $2A$.
The nearest token travels from position $2t+1$ to the port and enters the interlock.
The path is left in standard placement with deficit $t+1$.
Every other outside neighbor of the port is empty, so the schedule gives $S(W_y,y)$.
All slides reverse.
\end{proof}

To apply \cref{lem:local} throughout a scan, we specify the profile after each turn.
For a fixed bit vector and $0\le j\le\eta$, let $W_j$ consist of $T_j,T_{j+1}$, the $U$ positions of switches up to turn $j$ and the $V$ positions of later switches.
In each row, the switches using $U$ positions are precisely those to the left of the center in $W_j$.
Suppose there are $\nu$ such switches in this row.
The $k$th switch uses chain $k-1$ if $k\le\nu$ and chain $k$ otherwise.
The chosen vertices therefore lie on distinct chains and leave chain $\nu$ for the center, as in \cref{lem:chains}.
Thus, $W_j$ is a profile.
In particular, $W_0$ and $W_\eta$ are the left and right profiles.

The first claim shows that a successful scan lets us go from the placement $S(W_0,T_1)$ at the left end to $S(W_\eta,T_\eta)$ at the right end.
We will use it once in each direction to simulate a move.

\begin{claim}\label[claim]{cl:scan}
If the bit vector passes the scan, then $S(W_0,T_1)$ and $S(W_\eta,T_\eta)$ are reachable from each other by token-slides.
\end{claim}
\begin{claimproof}
We connect the two placements by carrying the deficit across the rows one turn at a time.\footnote{
The reading and writing routes and their concatenation adapt the round trip of Mouawad and Siebertz~\cite{MouawadSiebertz2026}.}
For $1\le j\le\eta$, we carry the deficit from $T_{j-1}$ in $W_{j-1}$ to $T_{j+1}$ in $W_j$, keeping $T_j$ fixed.
At each link, we use the score at the corresponding stage of the scan to verify the hypothesis of \cref{lem:local}.

Suppose first that turn $j$ carries a bit of value $\beta$.
We move the pivot from $T_{j-1}$ to $U_\beta$ along the $U$ arm, keeping $V_\beta$ fixed.
For a one, the route passes through $U_0,P,U_1$ as in \cref{fig:bit-turn}.
For a zero, it stops at $U_0$.
At each link of this arm, the other pivots consist of $T_j$ and one vertex per switch, with $U$ positions precisely for the earlier bits.
When the moving pivot passes through $P$, we omit it from $Q$, so its negative value does not enter the test.
By \cref{lem:values}\cref{itm:valuesc}, $\rho(Q)$ equals the score just before the bit.
Since the vector passes the scan, the score meets the threshold at $PU_1$ whenever this link is used.
The initial test gives positivity at the other links by \cref{lem:scan}\cref{itm:scana}.

Both $U_\beta$ and $V_\beta$ are now pivots.
We transfer the deficit from $U_\beta$ to $V_\beta$ by sliding tokens across the match in the opposite direction.
Neither pivot moves during this transfer.
We then move the pivot at $V_\beta$ along the $V$ arm to $T_{j+1}$.
With $U_\beta$ fixed, the other pivots give the positive score after reading the bit, and these links have threshold zero.

For an empty turn, we move the pivot along the single link $T_{j-1}T_{j+1}$ without advancing the scan.
The first and last turns use the initial and final tests, respectively.
At each other empty turn, the score is positive and the threshold is zero.

It remains to join these sequences.
The two centers in each $W_j$ are adjacent.
We transfer the deficit from $T_1$ to $T_0$ before starting, from $T_{j+1}$ to $T_j$ between turns $j$ and $j+1$, and from $T_{\eta+1}$ to $T_\eta$ at the end.
\end{claimproof}

In the three-vertex example, we illustrate the use of \cref{lem:local} on the outward crossing constructed in \cref{cl:scan}.
We start with $B_s$ and the marks in \cref{tab:marks}.
After turn $26$, the profile $W_{26}$ has centers $T_{26},T_{27}$.
We have read exactly the first $18$ bits (\cref{sec:rows}).
The first switch for $e_1$ in \cref{fig:reading}(a) carries bit $19$ at turn $27$.
To read this one, we keep $T_{27}$ fixed and move the pivot from $T_{26}$ through $U_0$ and $P$ to $U_1$ (see \cref{fig:bit-turn}).
At the link $PU_1$, the set $Q$ of other pivots consists of $T_{27}$, the $U$ positions of the first $18$ bits and the $V$ positions of the remaining bits.
Thus, $\rho(Q)$ is the score $8713$ computed in \cref{sec:score}.
Since the threshold is $8028$, \cref{eq:space} leaves room for $\alpha(8713-8028)=685\alpha$ more tokens after unloading through $P$.

The crossing in \cref{cl:scan} leaves all bits unchanged.
To simulate a move, we must also change the marks at the left end and the assignment at the right end.
For a bit vector and a chosen bit, let $W'_0$ and $W'_\eta$ be the left and right profiles obtained by changing just that bit.
The next claim lets us change one bit at a time, even when the intermediate vectors do not specify assignments.

\begin{claim}\label[claim]{cl:edit}
For every bit vector, the following changes are possible by token-slides.
\begin{enumerate}[(a)]
\item\label[eitem]{itm:edit-lower} For any lower bit, we can go from $S(W_0,T_1)$ to $S(W'_0,T_1)$.
\item\label[eitem]{itm:edit-upper} For any upper bit, we can go from $S(W_\eta,T_\eta)$ to $S(W'_\eta,T_\eta)$.
\end{enumerate}
\end{claim}
\begin{claimproof}
To change just one bit, we keep the extreme center in the opposite row fixed while we visit the chosen switch and return.
The value of that center will let us meet the thresholds even while we use $P$.
We follow only the turns in the row of the chosen switch.
Successive turns in this row share a center, so the end of one crossing is the start of the next.
We use the single link of each empty turn and the route through each intervening switch from \cref{cl:scan}, reversing the route when we approach from the right.

For a change from zero to one at turn $j$, the pairs below list the pivots of the two chains meeting the switch.
All other pivots stay fixed during this change.
A step along a link uses \cref{lem:local}, and a transfer between adjacent pivots leaves the profile unchanged.
\begin{enumerate}[(a)]
\item For a lower bit, we keep $T_0$ fixed and bring the deficit from $T_1$ to $T_{j-1}$ along the lower row.
The successive pairs are $(T_{j-1},V_0),\allowbreak (U_0,V_0),\allowbreak (P,V_0),\allowbreak (P,V_1),\allowbreak (U_0,V_1),\allowbreak (T_{j-1},V_1)$.
At $(P,V_0)$, we transfer the deficit from $P$ to $V_0$.
At $(P,V_1)$, we transfer it back from $V_1$ to $P$.
\item For an upper bit, we keep $T_{\eta+1}$ fixed and follow the upper row backwards from $T_\eta$ to $T_{j+1}$.
The successive pairs are $(U_0,T_{j+1}),\allowbreak (U_0,V_0),\allowbreak (P,V_0),\allowbreak (P,V_1),\allowbreak (U_1,V_1),\allowbreak (U_1,V_0),\allowbreak (U_1,T_{j+1})$.
We transfer the deficit from $V_0$ to $U_0$ at the first match.
We then use the two transfers involving $P$ as above and transfer from $U_1$ to $V_1$ at the other match.
\end{enumerate}

At every link of the approach, the change and the return, the other pivots consist of the fixed extreme center and one vertex per switch.
At a link on one arm, the other arm of the same switch retains its pivot.
When we move the pivot from $V_0$ to $V_1$ in the chosen switch, the pivot at $P$ stays fixed and contributes to $\rho(Q)$.
Only this switch can contribute a $P$.
Since the fixed center is extreme, \cref{lem:values}\cref{itm:valuesb} gives $\rho(Q)>\theta_{\max}$ without an assumption on the scan.
On the way back, we retrace the same route.
At each link we apply \cref{lem:local} with the current profile, and at each match we transfer the deficit between its two pivots.
The other pivots and the location of the deficit are thus restored.
Its amount may have changed, since it is determined by the new bit vector.
Reversing the entire sequence for a change from zero to one gives the change from one to zero.
\end{claimproof}

Erasing the marks at the end of a trip lets us start the next trip with different marks.
The next lemma combines the two claims to simulate an entire sequence of puzzle moves.

\begin{lemma}\label{lem:complete}
If $B_t$ is reachable from $B_s$ by puzzle moves, then $I_t$ is reachable from $I_s$ by token-slides.
\end{lemma}
\begin{proof}
We simulate each puzzle move by a trip across the rows and back, using \cref{cl:scan} to cross the rows and \cref{cl:edit} to change the bits at the two ends.
For each configuration $B$, the set $I(B)$ is $S(W_0,T_1)$ for the bits of $B$ without marks.
If $B_s=B_t$, then $I_s=I_t$, and no slide is needed.

For a move from $B$ to $B'$, \cref{lem:common-marks}\cref{itm:move} gives marks compatible with both configurations.
By the correspondence in \cref{sec:score} and \cref{lem:scan}\cref{itm:scanb}, both bit vectors with these marks pass the scan.
Starting at $I(B)$, we set the corresponding lower bits by \cref{cl:edit}\cref{itm:edit-lower} and cross the rows to $S(W_\eta,T_\eta)$ by \cref{cl:scan}.
At the right end, we use \cref{cl:edit}\cref{itm:edit-upper} to change the upper bits one at a time to those of $B'$, keeping the marks fixed.
With the bits of $B'$ and the same marks, we apply \cref{cl:scan} in reverse to return the deficit to $T_1$.
Erasing the marks gives $I(B')$.
By \cref{lem:profile}\cref{itm:apices}, these slides are possible in $G$.
Concatenating the sequences for successive moves proves the lemma.
\end{proof}

In the three-vertex example, the change from $B_s$ to $B_t$ takes place between placements~$3$ and~$4$ in \cref{fig:trip}.
We change the bits for $v_1,v_2$ and $e_1$ while keeping the marks at $v_3$ and $e_2$.
For $e_1$, changing $\mathtt{10001}$ to $\mathtt{00100}$ as in \cref{sec:score} unsets bits $19$ and $23$ and sets bit $21$.
Bits $20$ and $22$ stay zero because the edge is unmarked.
Thus, bit $19$ is recorded at $V_1$ in placements~$1$ and~$2$, at $U_1$ in placement~$3$, at $U_0$ in placement~$4$ and at $V_0$ in placements~$5$ and~$6$.

In both panels of \cref{fig:trip}, the horizontal position of a selected placement with profile $W_j$ is $j$, from $0$ on the left to $\eta$ on the right.
The detours in \cref{fig:trip}(b) use the reversibility of the slides in \cref{cl:scan}.
To return to placement~$2$, we follow an initial segment of the outward check and undo it.
To return to placement~$3$, we undo a final segment of that check and repeat it.
We can likewise undo and repeat a segment within either check.

\subsection{Recovering puzzle moves from token-slides}\label{sec:recover}

In this subsection, we prove the converse of \cref{lem:complete}.
We constructed both sequences in \cref{fig:trip} using \cref{cl:scan,cl:edit}.
Given an arbitrary sequence of token-slides from $I_s$ to $I_t$, we first show that each pivot change must meet the bound in \cref{lem:local}.
We then show that a passage across the rows cannot skip a required test.
Finally, we pair passages to recover the puzzle moves.

By \cref{lem:profile}\cref{itm:apices}, we can work in the path model.
We cannot assume that the entire deficit lies on one path or that an interlock reaches its neutral placement before its exposed end changes.
To recover the bound on each link, we count how many tokens are missing.
To rule out a shortcut along a diagonal, we must also determine where they are missing.

By \cref{lem:high}\cref{itm:stable}, an interlock cannot change its exposed end until its load drops below three.
We record every low interval, including those in which the same end is exposed again afterwards.
By \cref{lem:profile}\cref{itm:profile}, each low interval involves just one link $f$.
Both prescribed sets are all-high, so there is a high interval on either side.
The load at $f$ is three in the two neighboring all-high sets and two at the first set of the low interval.
The pivots outside the chain of $f$ form the same set $Q$ on both sides.
We call the record $(f,Q)$ described in \cref{sec:introduction} the \emph{trace} of this low interval.
For example, if the pivot changes from $x$ to $y$ at $f=xy$, then the profiles immediately before and after the interval are $Q\cup\{x\}$ and $Q\cup\{y\}$, respectively.
The trace omits the same chain on both sides, but it omits $x$ on entry and $y$ on exit.

In \cref{lem:local}, the bound $\rho(Q)\ge\theta_f$ sufficed to move the pivot along $f$.
The next lemma shows that every low interval requires this bound, even if the pivot returns to its original position.

\begin{lemma}\label{lem:payment}
For every trace $(f,Q)$ of a low interval, $\rho(Q)\ge\theta_f$.
Consequently, $Q$ contains at most one center.
\end{lemma}
\begin{proof}
To prove that the threshold is met, we count the missing tokens at the first set of the low interval.
The interlock still has load two, and each other interlock can hold at most one extra token.
Together these allowances are smaller than the factor $\alpha$ in \cref{eq:space}.

Let $W=Q\cup\{x\}$ be the preceding profile.
The first set of the low interval still uses $W$ in \cref{eq:missing}.
Since $\lambda_f=2$, the term of $f$ alone is $c_f(x)-1$.
All other terms are nonnegative, so $c_f(x)-1\le t(W)+m_H$.
It follows that $c_f(x)-t(W)\le m_H+1<\alpha$.
By \cref{eq:space}, the difference $c_f(x)-t(W)$ is $\alpha(\theta_f-\rho(Q))$.
An integer multiple of $\alpha$ strictly less than $\alpha$ is nonpositive.
Thus, $\rho(Q)\ge\theta_f$, even if the pivot returns to $x$.
Since $|Q|=d+1$ and $\rho(Q)\ge\theta_f\ge0$, the bound on $\rho(Q)$ in \cref{sec:valid} rules out two or more centers.
\end{proof}

We next consider the high interval between two successive low intervals.
Its profile $W$ stays fixed by \cref{lem:profile}\cref{itm:profile}, and only pivots can exchange tokens with the interlocks.
We need to know whether the pivots used at the two ends of the interval lie in the same component of $H[W]$.
Counting missing tokens on the private paths alone does not suffice.
A token can leave a private path and enter a high interlock, increasing the deficit while the interlock stays high.

To treat the first and last high intervals in the same way, we add two \emph{endpoint traces}, even when no interlock ever becomes low.
At each endpoint, the full placements determine the exposed ends of all links.
By the uniqueness argument in the proof of \cref{lem:profile}\cref{itm:profile}, the adjacent high interval therefore has the prescribed profile.
At each endpoint we placed the entire deficit at $T_1$.
The endpoint trace consists of the set $Q$ of all other prescribed pivots.
Thus, every high interval lies between consecutive traces.

For a high interval with profile $W$, let $Q,Q'$ be the sets of the preceding and following traces, respectively.
The two \emph{omitted pivots} are the unique ports $z,z'$ for which $W=Q\cup\{z\}=Q'\cup\{z'\}$.
They may coincide.
The \emph{omitted chain} of a trace is the unique chain with no pivot in its set $Q$.
For a low interval of $f$, this chain contains $f$.
For an endpoint trace, it contains $T_1$.

We identify each component $C$ of $H[W]$ with its vertex set.
To account for exchanges with interlocks, we define the \emph{shortfall} of $C$ by
\[
 \varepsilon(C)=\sum_{z\in C}t_z+\sum_{f:\,z_f(W)\in C}
 \bigl(c_f(z_f(W))+1-\lambda_f\bigr).
\]
The first sum counts missing tokens on the paths at the pivots of $C$.
The second sum counts an interlock only when its exposed end is a pivot in $C$.
We count missing tokens relative to the full count plus one, the upper bound in \cref{lem:high}\cref{itm:blocked}.
When the exposed end of an interlock is not a pivot, the next interlock toward the pivot blocks that end.
The interlock with this exposed end then contributes to no component.
The shortfalls of distinct components use disjoint sets of terms from the left side of \cref{eq:missing}.
All these terms are nonnegative, so the sum of the shortfalls is less than $2A$.

The following lemma shows why it suffices to count missing tokens separately in each component.
Each shortfall stays constant throughout a high interval, forcing the two omitted pivots to lie in the same component even when the slides use diagonals of $H$.

\begin{lemma}\label{lem:contact}
On a high interval with profile $W$, the following hold.
\begin{enumerate}[(a)]
\item\label[eitem]{itm:shortfall} For every component $C$ of $H[W]$, the shortfall $\varepsilon(C)$ is constant.
\item\label[eitem]{itm:contact} The pivots omitted by the two neighboring traces lie in the same component of $H[W]$.
\end{enumerate}
\end{lemma}
\begin{proof}
We prove conservation of the shortfall by checking how a single slide affects the two sums defining it.\footnote{
We adapt the component count of Mouawad and Siebertz~\cite{MouawadSiebertz2026} to the graph induced by the pivots, including its diagonals.}
At either end, the component containing the omitted pivot accounts for at least $A$ of a total less than $2A$.
It must therefore be the same component at both ends.
\begin{enumerate}[(a)]
\item A slide within an interlock interior or within a private path, including its port, changes no summand.
An exchange between an interior and a port uses the exposed end by \cref{lem:high}\cref{itm:stable}.
That end must be a pivot, since every nonpivot is blocked.
When a token enters the interlock, the deficit at the pivot and the load both increase by one.
Their contributions cancel in the shortfall of the component containing the pivot.
The reverse slide has the same property.

In a slide between ports, both ports must be pivots, since every nonpivot has at least two occupied neighbors in an interlock and neither neighbor moves.
In particular, no link can carry this slide, since a link has both ends on one chain.
The two pivots are adjacent in $H[W]$, so their opposite deficit changes cancel in the same component.
These cases exhaust the edges of the path model.

\item At a boundary with a low interval of $f$, the omitted pivot is $z_f(W)$ by \cref{lem:profile}\cref{itm:profile}.
The load is three, so the term of this interlock is $c_f(z_f(W))-2\ge A$.
At a prescribed endpoint, the deficit at $T_1$ alone is at least $A$.
By part~\cref{itm:shortfall}, each of the two components containing the omitted pivots has shortfall at least $A$ throughout the interval.
Since the total is less than $2A$, the two components coincide, even when the high interval consists of a single independent set.\qedhere
\end{enumerate}
\end{proof}

To follow progress along the rows, we need to locate a center in each trace.
An endpoint trace retains exactly one center by definition, whereas \cref{lem:payment} gives only an upper bound of one for a trace of a low interval.
The next lemma shows that every trace retains exactly one center and one vertex per switch.
The index of the center can change by at most one, as in the marker lemma of Mouawad and Siebertz~\cite{MouawadSiebertz2026}.

\begin{lemma}\label{lem:traces}
In the ordered sequence of traces from $I_s$ to $I_t$, the following hold.
\begin{enumerate}[(a)]
\item\label[eitem]{itm:frame} The set $Q$ of each trace contains exactly one center and one internal vertex of each switch.
Its omitted chain lies in the opposite row from its center.
\item\label[eitem]{itm:consecutive} For consecutive traces, the indices of their centers differ by at most one.
When the center changes, all chosen vertices of the switches stay fixed, and the intervening profile contains both consecutive centers.
\end{enumerate}
\end{lemma}
\begin{proof}
We prove the assertions about the centers and switches by induction on the traces.
For two successive traces, \cref{lem:contact} puts their omitted pivots in the same component of the intervening profile.
We distinguish whether the pivot omitted by the earlier trace is a center or lies in a switch.
Only in the first case can the center of the trace change.

\begin{enumerate}[(a)]
\item The first trace contains $T_0$ and all prescribed $V$ positions, and omits the chain of $T_1$.
For two successive traces with sets $Q,Q'$, let $W=Q\cup\{z\}=Q'\cup\{z'\}$ be the intervening profile.
By the induction hypothesis, $z$ is in the row opposite the center of $Q$.
By \cref{lem:contact}\cref{itm:contact}, the pivots $z,z'$ are in one component of $H[W]$.
No link joins two members of $W$, since it lies on a single chain.

\begin{itemize}
\item \textbf{Case 1 (the pivot $z$ is a center).}
There are two centers in $W$, one per row.
Since $Q'$ contains at most one center, $z'$ must be one of them.
All chosen vertices of the switches stay fixed.

\item \textbf{Case 2 (the pivot $z$ is internal to a switch).}
Let $j$ be the index of its turn.
The only center in $W$ lies in the opposite row.
Thus, neither $T_{j-1}$ nor $T_{j+1}$ belongs to $W$, so even the diagonal $T_{j-1}V_0$ cannot lead out of the switch.
The component of $z$ can contain only $z$ and the one vertex of this switch in $Q$.
The two vertices lie on different arms because a chain has only one pivot.
When they are connected, they are adjacent by a match or by one of the edges $PV_0$ and $PV_1$.
Removing $z'$ therefore leaves one vertex of this switch and preserves all other entries of $Q$.
\end{itemize}
In both cases, $Q'$ has one center and one vertex of each switch.
In a row with $d'$ switches, these $d'$ vertices occupy distinct chains.
The center occupies the remaining chain of its row, so the omitted chain lies in the opposite row.

\item Suppose the center retained by the trace changes.
By part~\cref{itm:frame} and the two cases above, $z$ and $z'$ are then the two distinct centers of $W$, one in each row.
By \cref{lem:contact}\cref{itm:contact}, these centers lie in the same component of $H[W]$.
A path joining them must cross the rows.
By the construction in \cref{sec:rows}, only edges joining consecutive centers cross between the rows (see \cref{fig:reading}(a)).
Since $W$ has just these two centers, they must be consecutive.\qedhere
\end{enumerate}
\end{proof}

For a trace with center $T_r$, we call $r$ its \emph{label}.
We call $0$ and $\eta+1$ the \emph{extreme labels} and $1,\dots,\eta$ the \emph{interior labels}.
The label depends on the center retained in $Q$.
Thus, a profile containing an extreme center can give an interior label if the extreme center is the omitted pivot.
Both endpoint traces have label $0$.

For a trace $(f,Q)$ of a low interval, let $\xi_i$ be the chosen vertex of the switch for bit $i$.
The $d$ noncenters of $Q$ each contribute a shift of $R_0$.
Cancelling the $d$ shifts in \cref{lem:payment} gives $p(T_r)+\sum_{i=1}^{d}p(\xi_i)\ge\theta_f$.
Every trace with an interior label comes from a low interval, since both endpoint traces have label $0$.
As $\theta_f\ge0$, \cref{lem:values}\cref{itm:valuesa} excludes every $P$ from $Q$ in such a trace.
The omitted pivot may still pass through $P$, as it does when we read a one in \cref{cl:scan}.

In a trace with an interior label, each $\xi_i$ therefore equals $U_\beta$ or $V_\beta$ for a well-defined bit $\beta$.
Between consecutive traces with interior labels, these bits cannot change.
Indeed, the proof of \cref{lem:traces} shows that the only changes within a switch that avoid $P$ use a match, which preserves the index $\beta$.
When the label changes, even at an extreme, all chosen vertices of the switches stay fixed.

A \emph{visit} is a maximal run of traces with the same extreme label.
Suppose that the chosen vertex of a switch changes between two consecutive traces of a visit.
By the proof of \cref{lem:traces}, this switch meets the chain omitted by the earlier trace.
The omitted chain may change from one trace to the next, but it always lies in the row opposite the center by \cref{lem:traces}\cref{itm:frame}.
Thus, during a visit at $0$, only the lower row can change.
At $\eta+1$, only the upper row can change.
The row being changed may temporarily use $P$, to which we assign no bit.

A \emph{passage} runs from the last trace of one visit to the first trace of the next visit when these visits are at opposite ends.
We call a passage from $0$ to $\eta+1$ an \emph{outward passage} and a passage in the other direction a \emph{return}.
In \cref{fig:trip}, the numbered placements locate the two checks and the horizontal coordinate gives the profile index $j$ along a prescribed route.
Here the index of the center retained by a trace lets us locate passages without assuming that the slides visit the intermediate numbered placements.

The next lemma shows that each passage checks one fixed bit vector, even when the labels change direction along the way.

\begin{lemma}\label{lem:passage}
Throughout a passage, all bits are defined and unchanged, and the resulting bit vector passes the scan of \cref{sec:score}.
\end{lemma}
\begin{proof}
To recover the scan despite backtracking, we isolate a crossing of each turn.
For a set bit, we locate the test at a change from $V_1$ to $U_1$.
The extreme turns give the end tests, and the initial test also settles all unset bits.

We read the traces of each passage starting at label $0$ and ending at label $\eta+1$.
For a return, we therefore read the traces in reverse chronological order.
Reversing the order interchanges entry and exit at each low interval but leaves its trace $(f,Q)$ and the bound in \cref{lem:payment} unchanged.
By \cref{lem:profile}\cref{itm:profile}, the pivot omitted on either side of the interval is an endpoint of $f$.
The properties of consecutive traces in \cref{lem:traces} also hold in either order.
All interior traces of the passage give the same bit vector by the preceding observations.
The first and last traces agree with the adjacent interior traces on all chosen vertices of the switches by \cref{lem:traces}\cref{itm:consecutive}.
Thus, the bit vector is fixed throughout the passage.

For $1\le j\le\eta$, we take the first occurrence of $j+1$ and the last occurrence of $j-1$ before it in this passage.
Since the label changes by at most one, the intervening traces form a nonempty run with label $j$.
By \cref{lem:traces}\cref{itm:consecutive}, the neighboring profiles have centers $T_{j-1},T_j$ and $T_j,T_{j+1}$, respectively.
The first trace of the run therefore omits the pivot $T_{j-1}$ on entry, and the last omits $T_{j+1}$ on exit.

Suppose that turn $j$ carries a set bit.
At the start of the run, the omitted chain contains $T_{j-1}$ and ends at $U_1$.
Hence, the chosen vertex of this switch lies on the $V$ arm.
At the end of the run, the omitted chain contains $T_{j+1}$ and begins at $V_1$, so the chosen vertex lies on the $U$ arm.
The bit is one throughout, so the two vertices are $V_1$ and $U_1$, respectively.
Some consecutive traces of the run therefore change this vertex from $V_1$ to $U_1$.
Both vertices are pivots in the intervening profile.
The earlier trace in our reading order retains $V_1$, so on exit from its low interval it omits $U_1$.
By \cref{lem:profile}\cref{itm:profile}, the link of this low interval must be incident with $U_1$.
In \cref{fig:bit-turn}, the only link incident with $U_1$ is $PU_1$.
Thus, the interlock carrying the test for this bit must become low.

At this earlier trace, the omitted chain ends at $U_1$.
By \cref{lem:chains}, the switches to the left of the current switch in its row use $U$ arms, while this switch and those to its right use $V$ arms.
In the opposite row, $T_j$ occupies the chain with index equal to the number of switches to its left.
Applying the same lemma in that row shows that, across both rows, the $U$ positions occur exactly at the switches before turn $j$.
These switches form a scan prefix, since we inserted only empty turns between successive bits.
By \cref{lem:values}\cref{itm:valuesc}, the sum $p(T_j)+\sum_{i=1}^{d}p(\xi_i)$ is the score just before the bit.
By \cref{lem:payment}, it meets the threshold of $PU_1$.

The first trace of the run for $j=1$ retains $T_1$ and omits $T_0$ on entry.
In the preceding profile, these centers occupy the first chains of their rows, so every switch uses its $V$ arm by \cref{lem:chains}.
The last trace of the run for $j=\eta$ retains $T_\eta$ and omits $T_{\eta+1}$ on exit.
In the following profile, these centers occupy the last chains of their rows, so every switch uses its $U$ arm.
By \cref{lem:values}\cref{itm:valuesc}, the sums at these two traces are the initial and final scores, respectively.
Both labels are interior, so each trace records a low interval.
By \cref{lem:profile}\cref{itm:profile}, these two intervals use the unique links incident with $T_0$ and $T_{\eta+1}$, respectively.
These links belong to the first and last turns.
These turns are empty, and their links carry the initial and final thresholds (\cref{sec:rows}).
Thus, \cref{lem:payment} gives both end tests.
By \cref{lem:scan}\cref{itm:scana}, the initial test alone gives positivity at every prefix, as required for every unset bit.
\end{proof}

By \cref{lem:passage,lem:scan}, the selection on each passage is exact and $R=L$.
By the correspondence in \cref{sec:score}, this selection gives an assignment that agrees with the marks, and $R$ is the sum of its unmarked weights.
Thus, the assignment is compatible with the marks.
To apply \cref{lem:common-marks}, we still need the same marks on an outward passage and the next return.
The following lemma completes the converse of \cref{lem:complete}, including sequences with repeated visits to the same end or no passage at all.

\begin{lemma}\label{lem:sound}
If $I_t$ is reachable from $I_s$ by token-slides, then $B_t$ is reachable from $B_s$ by puzzle moves.
\end{lemma}
\begin{proof}
To recover a sequence of puzzle moves, we pair each outward passage with the next return and use induction on these pairs to preserve the single vacancy.\footnote{
The use of common marks on the two passages and the recovery of successive assignments adapt the argument of Mouawad and Siebertz~\cite{MouawadSiebertz2026}.}
We first show that an excursion back to the same end preserves the row we need, namely the lower row between the two passages of a pair and the upper row between pairs.

Throughout a visit, the bits in the row containing the center stay fixed.
That row is the upper row at the left end and the lower row at the right end.
Its bits are defined at the first trace of the visit, either by the prescribed start or by the adjacent interior trace.
When the next visit is at the same end, all intervening traces have interior labels.
As we showed before \cref{lem:passage}, their bit values stay fixed even when a chosen vertex changes from one end of a match to the other.
At the two changes of label that bound this excursion, all chosen vertices of the switches stay fixed by \cref{lem:traces}\cref{itm:consecutive}.
Thus, an excursion back to the left end preserves the upper bits, and an excursion back to the right end preserves the lower bits.

If there is no passage, then every visit is at $0$, the label of the first trace.
Thus, the upper bits have their initial values at every trace.
Since these bits determine every vertex entry and edge direction at the prescribed endpoints, $B_s=B_t$ and the empty sequence of puzzle moves suffices.
Otherwise, since both endpoint labels are $0$, the passages alternate in direction, starting outwards and ending with a return.
The two assignments in each pair are compatible with the same marks, since the lower bits cannot change during a visit at the right end or on an excursion back to it.

The upper bits agree with those of $B_s$ until the first outward passage, even if the sequence first makes several excursions back to the left end.
Suppose that an outward passage records a configuration reachable from $B_s$.
By \cref{lem:common-marks}\cref{itm:same}, the return records the same configuration or the result of one legal move.
In either case, the return again records a reachable configuration with one vacancy.
After the return, the upper bits stay fixed throughout all visits and excursions at the left end until the next outward passage or the prescribed endpoint.
Thus, the next outward passage, if present, records the same configuration as the preceding return, and the last return gives $B_t$.
Deleting consecutive repetitions of the same configuration gives the required sequence.
\end{proof}

\subsection{Size of the construction}\label{sec:size}

In this subsection, we bound the size of the instance constructed in \cref{sec:construction} and the time needed to produce it.
We count the ports and links of $H$ and bound the number of vertices added at each one.

We use one initial empty turn, at most one before each of the $d=6n+5m$ bits and at most two at the end.
Thus, $\eta\le2d+3$.
Each switch adds five ports and has five links, whereas an empty turn adds no port and has one link.
Hence, $H$ has $n_H=\eta+2+5d$ ports and $m_H=\eta+4d$ links, both $O(N)$.

The number of vertices we add at a port or a link depends on the offset $A$ and the capacities.
Each of the $d$ coefficients in \cref{sec:score} has absolute value less than $6K$.
Since $K=2n+1$ and $L=9K$, summing the absolute values and adding $L+1$ gives $\mu\in O(nN)$.
Every event in \cref{tab:choices} has length $\ell_i\le2$ and both ranks are at most $T=2N$.
Hence, $\Phi(b_i)-\Phi(a_i)=\ell_i(a_i+b_i+2\mu)$ is $O(nN)$.
By the formulas in \cref{sec:rows}, both $|p(U_1)|$ and $|p(V_1)|$ are at most $\Phi(b_i)-\Phi(a_i)+|r_i|$, which is $O(nN)$.
Summing over the switches gives $\Psi\in O(nN^2)$.
Both $Z=\mu(1+T)$ and $\theta_{\max}=\mu+\Phi(T)-L$ are $O(nN^2)$, so $J$ is also $O(nN^2)$.
Since $\alpha=m_H+2$ is $O(N)$, the offset $A=20\alpha J+m_H+3$ is $O(nN^3)$.
Since $c_f(z)\le A+10\alpha J$ by \cref{sec:lock}, each capacity is $O(nN^3)$ as well.

Each private path has $4A$ vertices including its port, and we add one apex per path.
The interlock on $f$ adds $2b_f+4a_f+2$ vertices.
Thus, the number of vertices of $G$ is $n_H(4A+1)+\sum_f(2b_f+4a_f+2)$.
Since there are $O(N)$ ports and links, this number is $O(nN^4)$ and hence $O(N^5)$.

The input lists the vertices and edges of $D$ individually, so its length is at least $N$ even when $D$ has parallel edges.
All integers in the formulas of \cref{sec:construction} have polynomially bounded magnitude.
Each stack adds one vertex and two edges, and we can determine the prescribed positions of the tokens directly from the two configurations.
Thus, we can construct $(G,I_s,I_t)$ in polynomial time.

\subsection{Proof of the main theorem}\label{sec:conclude}

In this subsection, we combine our polynomial-time reduction with the hardness result of \cref{lem:source} to prove \cref{thm:main}, which we restate for convenience.
\mainthm*
\begin{proof}
Since \prob{Token Sliding} belongs to $\mathsf{PSPACE}$ on arbitrary graphs~\cite{BanerjeeHoang2026,MouawadSiebertz2026}, it suffices to prove hardness by reduction from \prob{Subway Shuffle Reconfiguration}.
The source problem is $\mathsf{PSPACE}$-hard by \cref{lem:source}.
Given an instance $(D,\chi,B_s,B_t)$, we construct $(G,I_s,I_t)$ as in \cref{sec:construction}.
By \cref{lem:profile}\cref{itm:apices}, $G$ is maximal outerplanar and $I_s,I_t$ are independent sets of the same size $k_0$.
It follows from \cref{lem:complete,lem:sound} that $B_t$ is reachable from $B_s$ by puzzle moves if and only if $I_t$ is reachable from $I_s$ by token-slides in $G$.
The construction takes polynomial time by \cref{sec:size}.
Hence, \prob{Token Sliding} is $\mathsf{PSPACE}$-complete even for maximal outerplanar graphs.
\end{proof}

\section*{AI declaration}

We had used \prob{Subway Shuffle Reconfiguration} in our proof for graphs of treewidth exactly two~\cite{BanerjeeHoang2026}, but the output graphs were not outerplanar.
We realized that the subroutine of two rows of switches and interlocks used by Mouawad and Siebertz~\cite{MouawadSiebertz2026} could also be used by us to build a triangulated polygon using \prob{Subway Shuffle Reconfiguration}.
This actually improves their result for outerplanar graphs by extending it to maximal outerplanar graphs.
We then used OpenAI Codex (\texttt{gpt-6.3-astra}) over several iterations to come up with the proof.
Codex was also used in polishing and revising the manuscript.

A Lean formalization of our results is available at \url{https://github.com/hoanganhduc/TS-Maximal-Outerplanar}.

\section*{Acknowledgement}

Duc A. Hoang's research was supported by the Vietnam National University, Hanoi under the project QG.25.07 ``A study on reconfiguration problems from algorithmic and graph-theoretic perspectives''.

\printbibliography
\end{document}